\documentclass[11pt]{article}
\usepackage[a4paper,left=25mm,right=25mm,top=23mm,bottom=23mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{enumitem,microtype,needspace}
\setlist[enumerate]{topsep=4pt,itemsep=2pt,parsep=0pt}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Integral Hodge cokernels on simple abelian varieties}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Integral Hodge Cokernels of One-Cycles on Simple Principally Polarized Abelian Varieties},
  pdfkeywords={Integral Hodge classes, Jacobians, real multiplication, monodromy}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\ZZ}{\mathbb Z}\newcommand{\QQ}{\mathbb Q}\newcommand{\FF}{\mathbb F}
\newcommand{\etale}{\'etale}\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\CC}{\mathbb C}\newcommand{\D}{\mathcal D}
\allowdisplaybreaks[2]
\begin{document}
\title{Integral Hodge Cokernels of One-Cycles on Simple Principally Polarized Abelian Varieties}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
We prove that every finite abelian group $M$ occurs as the cokernel of the integral cycle class map for one-cycles on a simple principally polarized complex abelian variety $Y$, with target the integral Hodge classes. All rational Hodge classes on every power of $Y$ are generated by divisors, yet the integral cokernel for one-cycles on $Y^k$ is a direct sum of $\binom{k+1}{2}$ copies of $M$. Both the order of the minimal curve class modulo algebraic classes and the least positive scalar factoring through a product of Jacobians equal $\exp M$. We first detect exact prime powers on quotients of hyperelliptic Jacobians. We then use real multiplication to separate the cyclic factors of $M$ in a single simple variety. The construction also prescribes mixed cokernels for several quotients of one Jacobian.

\end{abstract}
\noindent\textbf{Keywords:} Integral Hodge classes, Jacobians, real multiplication, monodromy.

\noindent\textbf{2020 Mathematics Subject Classification:} 14C25, 14C30, 14K12, 14H40.

\section{The realization problem}
How much information is lost when one passes from integral to rational Hodge classes? For curves on a principally polarized abelian variety, one can measure the obstruction to algebraicity by the order of the minimal curve class modulo algebraic classes. This order is a single integer. It cannot distinguish, for instance, a cyclic group of order twelve from a group with an additional cyclic summand of order four. We ask which groups can occur when the variety is simple and every rational Hodge class on every power is generated by divisors.

For a complex abelian variety $A$ of dimension $g$ write
\[
 \D(A)=\frac{H^{2g-2}(A,\ZZ)\cap H^{g-1,g-1}(A)}
 {\mathrm{cl}(\mathrm{CH}_1(A))}.
\]
For a principal polarization $\theta$ let $d_A$ be the order in this group of $\theta^{g-1}/(g-1)!$, and $s_A$ the least positive $m$ for which $[m]_A$ factors through a product of Jacobians of smooth projective connected curves. All maps between abelian varieties in such factorizations are homomorphisms.

\begin{theorem}\label{main}
Let $M$ be a finite abelian group and let $r\ge1$ be at least its minimum number of generators. There exists a simple principally polarized complex abelian variety $Y$ with endomorphism ring the full ring of integers of a totally real field of degree $r$ and
\[
 \D(Y^k)\simeq M^{\oplus\binom{k+1}{2}}\quad(k\ge1),\qquad
 s_Y=d_Y=\exp M.
\]
Here $\exp 0=1$. All rational Hodge classes on these powers are generated by divisors.
\end{theorem}

For example, take $M=\ZZ/4\oplus\ZZ/12$. The minimal class has order twelve, as it would for $M=\ZZ/12$. The difference is already visible at the prime two, where the first group has two cyclic factors of order four. On $Y^2$ there are three copies of $M$, two from the factors and one from the mixed term. We allow the dimension of $Y$ to grow.

How can we keep the two factors of order four separate without taking a product? Our construction uses a product in a special fiber, where projections distinguish the two obstructions. Monodromy ensures simplicity on a very general fiber.

\subsection{The two steps in the construction}
\emph{Detecting an exact order.}
Beckmann and de Gaay Fortman \cite{BG} relate the integral Hodge conjecture for one-cycles to the minimal class and prove it for products of Jacobians. Engel, de Gaay Fortman and Schreieder \cite{EGS315} obtain an evenness obstruction on a very general principally polarized abelian variety of dimension at least four. Engel and Schreieder \cite{ES} give prime divisibility in a range depending on codimension. For the Jacobian index see \cite{HX}. Its Theorem~5.2 proves nonformality for the complete graph on $2p+1$ vertices for odd $p$. The real multiplication bound in \cite[Theorem 3]{HX2} concerns Euler characteristics of line bundles in field degree equal to the dimension. Here we prescribe the entire cokernel for one-cycles.

We start with a quotient of a Jacobian for which the Abel curve gives an upper bound $N$. To get equality we have to exclude every scalar $m$ not divisible by $N$, including multiples of all the primes dividing $N$. For example, at level eight it is essential to exclude four. In Theorem~\ref{thm:cech317} the possible scalars on a truncated polynomial cochain diagram over $D=\ZZ/p^a$ form precisely the ideal
\[
                    \operatorname{lcm}(1,\ldots,d)D
                   \qquad(n\ge 2d).
\]
The test uses the quotient by within-block differences and translates polynomials in the dual of that quotient. It gives a necessary condition on continuous cochains. The converse proved here is confined to the truncation.

The geometric step follows the degeneration strategy of \cite{EGS315}. We transport the integer $m$ itself through a diagram of rooted graphs. The virtual section of the altered boundary supplies a chain of relative degree one. A transfer using its faces preserves $m$ even if the alteration has degree divisible by $p$. Independent nodes on a hyperelliptic curve let us test the resulting map at every prime power dividing $N$ on the same quotient.

\emph{Separating the cyclic factors.}
We use Hecke correspondences on Jacobians, as in the work of Ellenberg \cite{Ell}. Our covers have rational base, outside the large base genus range of Landesman, Litt and Sawin \cite{LLS}. The compact-type limit of our covers contains several copies of the same hyperelliptic Jacobian. At a split prime the different places of the endomorphism field distinguish summands of this product. We arrange the integral lattices on the special fiber, then use monodromy to ensure simplicity on the very general fiber. The special projections are used only after specializing a proposed algebraic class. This order is crucial since a simple general fiber has no such projections.

\subsection{Why the power formula involves mixed classes}
We call $\D(A)$ the defect of $A$. To compute the defect of a power, it suffices to calculate two groups, one on a single factor and one on a pair of factors.

For principally polarized $A_i,A_j$ let $\mathcal B_{ij}$ be $\Hom(A_j,A_i)$ modulo the subgroup of maps factoring through products of Jacobians. For $i=j$ this refers to a mixed term between two copies.
\begin{lemma}\label{mix}
The defect of a product is the direct sum of the defects of its individual factors and one $\mathcal B_{ij}$ for every unordered pair of positions. Moreover $s_A\mid d_A$.
\end{lemma}
\begin{proof}
Use Poincar\'e duality to work in $H_2$. Its integral decomposition has individual exterior squares and mixed tensors $H_1(A_i)\otimes H_1(A_j)$. A mixed tensor of Hodge type $(-1,-1)$ is a Hodge map from $H_1(\widehat A_j)$ to $H_1(A_i)$ via the duality pairing. Such maps are exactly homomorphisms, by complex uniformization and projectivity. Choose the sign of the identification so the diagonal of the minimal class gives the inverse polarization. Indeed in a symplectic basis the minimal class is dual to $\sum e_t\wedge f_t$, which gives the inverse alternating tensor. An individual exterior square injects into the mixed tensor on two copies by this diagonal operation, with image the alternating tensors, equivalently the self-adjoint maps under the polarization. This identification is integral even at two, since the antisymmetrized elementary pairs are a basis.

Normalize a curve and translate its map to send a base point to zero. The two maps are induced by $f:J_C\to A_i$, $h:J_C\to A_j$. The Abel curve has the minimal class by the Poincar\'e formula, so the mixed tensor is $f\lambda_C^{-1}\widehat h$, or $fh^\dagger$ after polarization. Conversely every sum of such maps is obtained by adding images of Abel curves. Subtract the two individual projections supported on the axes to isolate a mixed entry. Projections and inclusions give the claimed direct sum, also for more factors. Applying the diagonal to a representative of $d_A$ times the minimal class gives the divisibility. The same argument shows that $s_A$ is the exponent of $\mathcal B_{AA}$, since the factorization subgroup is an ideal.
\end{proof}

\paragraph{Several quotients of one Jacobian.}
The construction gives more control than is needed for Theorem~\ref{main}. We can choose several quotients of a single simple Jacobian and prescribe the mixed group for each pair, subject to explicit inequalities on the local lengths. Even the source Jacobian can be fixed in advance for all arrays within given bounds. We state the precise result as Theorem~\ref{array} in Section~\ref{sec:positions}.

\paragraph{How the proof fits together.}
For the one-variety case the task is to make both $\D(Y)$ and $\mathcal B_{YY}$ isomorphic to $M$. Lemma~\ref{mix} then accounts for the $k+\binom{k}{2}$ copies on $Y^k$. Three ingredients enter the proof in Section~\ref{sec:assembly}.
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item \emph{Exact order.} Theorem~\ref{thm:hyp317} produces a cyclic obstruction of order $N$. Its proof combines the finite coefficient test of Theorem~\ref{thm:cech317} with the integral descent of Lemma~\ref{lem:local317}.
\item \emph{Simplicity.} Lemma~\ref{mon} places the hyperelliptic curve from the first step in a degeneration of Jacobians with real multiplication. Corollary~\ref{endo} identifies the endomorphisms and rational Hodge classes of the very general fiber.
\item \emph{Integral classes.} Lemma~\ref{lem:planes315} determines the denominators allowed by the Hodge lattice. Specialization to the hyperelliptic factors rules out all extra denominators for algebraic classes.
\end{enumerate}
Appendix~\ref{matrixproof} gives a second calculation of connected monodromy for the same family. The proof in the text is complete without it.

\section{A finite coefficient obstruction on partitions}
\label{sec:four316}

The geometric argument in Section~\ref{sec:scalar} will give a map of cochain diagrams acting by an integer $m$ in degree one. Here we ask what this forces on $m$. The key point is that compatibility with merging blocks constrains the higher differences of a polynomial. Readers interested first in the geometric application can pass from the definition of $L$ below to Theorem~\ref{thm:cech317}.

For a finite free $\ZZ_p$-module $U$ write $C_p(U)$ for continuous inhomogeneous group cochains on $U^\vee$ with coefficients $\ZZ_p$, functorial by duality. We use cohomological grading. Put $\mathcal L(d)=\lcm(1,\ldots,d)$.

Fix a prime $p$, write $R=\ZZ_p$, and put $n\ge2$. Let $P$ be
the poset of partitions of $V=\{0,1,\ldots,n\}$, ordered from
the discrete partition to the one-block partition $\top$.
Work with covariant diagrams of $R$-modules on $P$, taking
tensor products pointwise over $R$. In this section only, $M$ denotes the constant diagram $R^n$ and has no connection with the prescribed finite group. It has basis $e_1,\ldots,e_n$, with the convention $e_0=0$.
For $\pi\in P$, let $N(\pi)$ be free on the blocks of $\pi$
other than the block containing $0$. A basis vector maps to
the block containing it under coarsening, or to zero for the
block of $0$. The quotient sending $e_i$ to the class of the
block of $i$ defines the exact sequence
\[
             0\longrightarrow L\longrightarrow M
               \longrightarrow N\longrightarrow0 .
\]
Thus $L(\pi)$ is spanned by $e_i-e_j$ for $i,j$ in the same
block. These are precisely the lattices attached to flats of
the graphic matroid of the complete graph on $V$.

We transfer a scalar on $L$ to the quotient $N$ by resolving the differences of polynomials under translations. For this we need a vanishing range for higher extensions. All $\operatorname{Ext}$
groups below are in the diagram category.

\begin{lemma}\label{lem:quotext316}
For $k\ge1$ and $0\le q\le n-2$,
\[
 \operatorname{Ext}^q(N^{\otimes k},N)=
 \begin{cases}
 R\cdot\mathrm{id}_N & k=1,\ q=0,\\
 0 &\text{otherwise}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
For a partition $\rho$ let $P_\rho$ be the free representable
diagram, with value $R$ on $\pi\ge\rho$ and zero elsewhere.
In particular $P_\rho\otimes P_{\rho'}=P_{\rho\vee\rho'}$.
For a nonempty $S\subseteq V$ let $\sigma_S$ collapse $S$
to one block and leave all other vertices separate. A projective
resolution $Q_\bullet$ of $N$ has terms
\[
 Q_a=\bigoplus_{\substack{|S|=a+1\\S\ne\{0\}}}P_{\sigma_S}
       \qquad (a\ge0).
\]
Use the signed boundary of the ordered simplex on $V$, omitting
the face $\{0\}$, and augment each vertex $i\ne0$ by the
image of $e_i$. Indeed at $\pi$ these are the ordinary chains
of the disjoint union of the simplices on its blocks, relative
to the vertex $0$. The relative zeroth homology is $N(\pi)$
and the higher groups vanish. Tensoring $k$ such resolutions
gives a projective resolution of $N^{\otimes k}$, by the join
formula and pointwise freeness.

After applying $\Hom(-,N)$ the summand at $(S_1,\ldots,S_k)$
has value $N(\sigma_{S_1}\vee\cdots\vee\sigma_{S_k})$. The
coboundaries add a vertex to a set with the usual signs and
apply the coarsening map. We first compute cohomology in
the $S_1$ direction. Write $\pi=\bigvee_{i=2}^k\sigma_{S_i}$,
taking the empty join to be discrete. The cochains in this
direction have values $N(\pi\vee\sigma_S)$ on the faces $S$
of the simplex relative to $0$.

If $\pi=\top$ they are zero. Otherwise these cochains are
a quotient of the acyclic relative cochains with constant value
$N(\pi)$. On each face $S$ the kernel identifies with
\[
       K(S)=\ker\big(R[\pi(S)]\xrightarrow{\ \mathrm{sum}\ }R\big),
       \qquad
       \pi(S)=\{D\in\pi:D\cap S\ne\varnothing\}.
\]
Indeed the kernel is spanned by the differences of the blocks
meeting $S$, with the block of $0$ interpreted as zero.
These identifications commute with inclusion of faces.
Since $K(\{0\})=0$, its cochains can equally be taken on
the ordinary simplex. The ordinary cochains with coefficients
$R[\pi(S)]$ split over the blocks $D$ as the relative cochains
of the simplex on $V$ modulo the face on $V\setminus D$.
Each is acyclic because the complementary face is nonempty.
The sum map to the ordinary constant cochains therefore gives
$H^1(K)=R$ and no other cohomology. Hence the first direction
has only degree-zero cohomology, free of rank one. A generator
is the cocycle assigning to vertex $i$ the class of $e_i$ in
$N(\pi)$, since it has a unit coordinate at any vertex outside
the block of $0$. These generators are compatible with all
coarsenings for which the target partition still has more than
one block.

For $k=1$ this gives the identity. For $k\ge2$ the remaining
complex is the tensor product of $k-1$ relative simplex
cochain complexes with constant coefficients $R$, with the
summands of join $\top$ set to zero. More precisely it is the
quotient by the subcomplex supported on these tuples, since
further enlarging any set preserves the top join. The full
tensor product is acyclic. A tuple in the omitted subcomplex
has degree
\[
                  \sum_{i=2}^k (|S_i|-1)\ \ge\ n ,
\]
since connecting all $n+1$ vertices requires at least $n$
mergers. The quotient thus has zero cohomology through
degree $n-2$. There is only one row after taking cohomology
in the first direction, so this computes the required groups.
\end{proof}
\paragraph{The endpoint with integral and finite coefficients.}
The same calculation works for the target $N_D=N\otimes_R D$ with $D=R$ or $R/p^aR$. We keep the projective resolution over $R$ and compute Hom directly into $N_D$. The facewise kernel and augmentation sequences used above are split over $R$ on each face. The vertex cocycle still generates: projection to one coordinate outside the base block takes it to $1$. Inserting this cocycle in first degree zero gives a cochain map from the remaining quotient complex, since coarsening to the top kills it. Filtering its cone by the remaining degrees gives acyclic columns. For $k=2$ the omitted subcomplex is just $D$ in degree $n$, so the connecting map gives
\[
             \operatorname{Ext}^{n-1}(N^{\otimes 2},N_D)\simeq D.
\]
In particular the endpoint $n-2$ cannot be raised uniformly in the tensor calculation. This does not prove optimality of the hypothesis on $n$ in the scalar test.

\subsection{Integer-valued polynomial cochains}

For $R=\ZZ_p$, let $E^q_d(U)$, $q\ge1$, denote the $R$-module of
polynomials over $\QQ_p$ on $(U^\vee)^q$ of total degree at
most $d$, integral-valued on that lattice and zero when any
argument is zero. Use the inhomogeneous group coboundary
$\delta$ and put $E^0_d=0$. This is a subcomplex of the
continuous cochains. In coordinates its basis consists of
products of binomial polynomials $\binom{z_j}{a_j}$, with at
least one positive index in each argument. Indeed successive
finite differences at zero give the coefficients in this
basis, and integrality of the binomial polynomials follows
by continuity from the nonnegative integers.
The associated graded terms of the degree filtration are
\[
 \operatorname{gr}_b E^q_d(U)=
   \bigoplus_{\substack{a_1+\cdots+a_q=b\\a_i>0}}
              \Gamma^{a_1}U\otimes\cdots\otimes\Gamma^{a_q}U .
\]
Here the leading polynomial belonging to a symmetric tensor
$t$ of degree $a$ is $t(z,\ldots,z)/a!$. This identifies the
integral lattices by the displayed basis and is functorial.
In weight $b$ the complex is the dual of the weight-$b$ reduced bar complex of $\mathrm{Sym}(U^\vee)$, since addition dualizes multiplication. The Koszul resolution on a basis gives Tor only in degree $b$, free with value $\bigwedge^b U^\vee$. Duality is exact here by freeness of the terms and homology. Thus the graded cohomology is $\bigwedge^b U$ in degree $b$. The lower filtration has no terms in degrees $\ge b$, so the filtration gives free cohomology and $H^1=U$ for $d\ge1$.
\subsection{A vanishing principle for functions of blocks}

Fix $n\ge2$, now independent of the prime $p$. Use $R=\ZZ_p$
and let $D$ be either $R$ or $R/p^aR$ for $a\ge1$.
Write $U_D=U\otimes_R D$ and use extensions of diagrams of
$R$-modules. For a partition $\pi$ let $X_\pi$ be its finite
pointed set of blocks, based at the block of zero. Its
reduced free $R$-module is $N(\pi)$. If $F$ is a covariant
functor of $t$ finite pointed sets with values in $R$-modules,
write $F_\Delta(\pi)=F(X_\pi,\ldots,X_\pi)$.

\begin{lemma}\label{lem:blocks317}
Suppose $t\ge2$ and $F$ is zero whenever any argument is
the one-point set. Then
\[
          \operatorname{Ext}^b(F_\Delta,N_D)=0
                    \qquad(0\le b\le n-2).
\]
\end{lemma}
\begin{proof}
By the preceding calculation $\operatorname{Ext}^b(N^{\otimes k},N_D)=0$ throughout this range for $k\ge2$. We reduce to these tensor powers without applying reduction to an exact sequence of arbitrary functors.

For a finite pointed set $S$ use the reduced representable
\[
 P_S(X)=R[\Hom_*(S,X)]/R[0],
\]
where $0$ denotes the constant based map. If $S$ has $m$
nonbase elements, the unreduced module is $R[X]^{\otimes m}$.
The natural splitting of $R[X]$ into the basepoint line and
the span of $[x]-[*]$ shows that $P_S$ is a direct sum of
positive tensor powers of the reduced free module. For $t$
variables take the external tensor product of these reduced
representables. They generate the functors in the statement.
In fact a chosen element of $F(S_1,\ldots,S_t)$ gives a
map from this product by evaluation, since a constant map
in any slot acts as zero. Taking all choices gives a
surjection. Its kernel still vanishes when any variable
is a point, so we may repeat to obtain a resolution.

Work on a skeleton of pointed sets of size at most $n+1$. Evaluation on the block diagrams is exact. Write $K_0=F_\Delta$ and
$0\to K_{j+1}\to P_j\to K_j\to0$
for the successive evaluated presentations. Each $P_j$ is a sum of powers $N^{\otimes k}$ with $k\ge t$. The vanishing extends to arbitrary sums by applying Hom into an injective resolution of $N_D$ and using exactness of products. Thus $\Hom(K_j,N_D)$ injects into $\Hom(P_j,N_D)=0$ for every $j$. For $1\le b\le n-2$ both adjacent Ext groups of $P_j$ vanish, so
\[
   \operatorname{Ext}^b(K_j,N_D)
    \simeq\operatorname{Ext}^{b-1}(K_{j+1},N_D).
\]
After $b$ steps this is zero. No projectivity of the evaluated $P_j$ or flatness of $D$ is needed.
\end{proof}

\subsection{The difference complex}

Use the positive polynomial cochains $E^\bullet_d$ of
Section~\ref{sec:four316}. The variable on which an element of
$E_d^q(M)$ is evaluated is denoted by
$x=(x_1,\ldots,x_q)\in(M^\vee)^q$. Put
\[
 G^\bullet=E_d^\bullet(M)/E_d^\bullet(L).
\]
The injection in this definition is inflation along the
surjection $M^\vee\to L^\vee$. For $t\ge1$ define $T_t^q$
to consist of integral-valued polynomials of total degree at
most $d$ in the variables
\[
       x\in(M^\vee)^q,\qquad
       y_1,\ldots,y_t\in(N^\vee)^q .
\]
Require vanishing when an entire $y_i$ is zero, and when
all the entries in any one position $j$ of the $q$-tuples
are zero. Thus $T_t^q=0$ for $t>d$ or $q>d$. The ordinary
group cochain differential in the $q$ positions defines
$T_t^\bullet$. The first difference
\[
        (\Delta f)(x,y_1)=f(x+y_1)-f(x)
\]
uses the inclusion $N^\vee\subseteq M^\vee$ and defines a
map of complexes $G^\bullet\to T_1^\bullet$.

\begin{lemma}\label{lem:diff317}
This map is injective. For the cokernel $Q^\bullet$,
if $n\ge2d$ then
\[
                 \Hom_{\rm D}(Q^\bullet,N_D)=0 .
\]
Here and below $\mathrm D$ denotes the derived category of
diagrams, with $N_D$ in degree zero.
\end{lemma}
\begin{proof}
Fix $q$. The augmented sequence in the translation variables is
\[
 0\to E_d^q(L)\to E_d^q(M)\xrightarrow{\Delta}T_1^q
       \longrightarrow T_2^q\longrightarrow\cdots
       \longrightarrow T_d^q\to0 .
\]
The differential from $t$ to $t+1$ is the alternating sum
of the faces. The first face replaces $x$ by $x+y_1$ and
drops $y_1$, the internal faces add consecutive $y$'s,
and the last drops $y_{t+1}$. These operations commute with
the group cochain differential because the substitutions are
homomorphisms on each position of a tuple.

To check exactness choose a splitting at one partition and
write $x=(z,u)$ with $z\in(L^\vee)^q$ and $u\in(N^\vee)^q$.
Use successive coordinates
$u_0=u$, $u_i=u+y_1+\cdots+y_i$.
The faces now just delete one of the $u_i$, and the
normalization in the translation variables is vanishing on
consecutive equalities. Insertion of zero as a new first
coordinate is a contracting homotopy of the augmented
complex over $z$. In fact a repeated adjacent pair remains repeated after insertion, and a position with all inputs zero stays zero, including at the new vertex. The contraction substitutes integral linear forms and hence preserves both integral values and the degree bound. It need only exist at each partition.

For $t\ge2$ the functor defining $T_t^q$ has $t$ independent
pointed-set arguments. In the $i$th argument use the dual
of its reduced free module for the variables of $y_i$,
keeping $x$ fixed. The polynomial substitution is covariant
in those free modules. Normalization makes the functor zero
when any argument is a point. Thus Lemma~\ref{lem:blocks317}
applies. Write $Z_2=Q^q$ and $Z_t$ for the kernel at $T_t^q$ for $2\le t\le d$, identifying $Q^q$ with its image by exactness. Put $Z_{d+1}=0$. The short exact sequences
$0\to Z_t\to T_t^q\to Z_{t+1}\to0$
give injections
\[
 \operatorname{Ext}^{q+t-2}(Z_t,N_D)\hookrightarrow
 \operatorname{Ext}^{q+t-1}(Z_{t+1},N_D),
\]
since $\operatorname{Ext}^{q+t-2}(T_t^q,N_D)=0$ for $1\le q\le d$ by $q+t-2\le 2d-2\le n-2$. The final target vanishes because $Z_{d+1}=0$, not by a vanishing claim in degree $n-1$. Thus $\operatorname{Ext}^{q}(Q^q,N_D)=0$. The finite filtration of $Q^\bullet$ by the subcomplexes starting in successive degrees has quotients $Q^q[-q]$. Mapping into $N_D$ proves the assertion.
\end{proof}

\paragraph{A single complex for the obstruction.}
As a check, put $T_t^q$ in degree $q+t-2$ for $t\ge2$, with differential the group differential plus $(-1)^q$ times the translation differential. The unsigned translation map $Q^\bullet\to T_2^\bullet$ lands in horizontal cycles and induces a quasi-isomorphism to the total complex by row exactness. The last term $(q,t)=(d,d)$ therefore requires Ext in degree $2d-2$, even when $n=2d$.

\subsection{Transporting a scalar and reading its denominator}

\begin{theorem}[Integral and finite coefficient test]\label{thm:cech317}
Let $d\ge2$ and $n\ge2d$. Suppose there is a morphism
\[
          E_d^\bullet(L)\longrightarrow L_D[-1]
\]
in the derived category inducing multiplication by $m\in D$
on linear cochains, followed by reduction when appropriate.
Then
\[
                   m\in\mathcal L(d)D .
\]
In particular the same holds if one starts with a morphism
from $C_p(L)$ having this effect on $H^1$.
\end{theorem}

\begin{proof}
\emph{Transfer to the quotient.}
Let $a:E_d^\bullet(L)\to L_D[-1]$ be the given morphism. At the terminal partition $\top$, $L(\top)=M(\top)=R^n$. Form the constant morphism $h$ from $a(\top)$. Naturality of the unit from a diagram to its constant terminal value gives a commutative square
\[
\begin{array}{ccc}
 E_d^\bullet(L)&\longrightarrow&E_d^\bullet(M)\\
 {\scriptstyle a}\downarrow&&\downarrow{\scriptstyle h}\\
 L_D[-1]&\longrightarrow&M_D[-1].
\end{array}
\]
Indeed evaluation and the constant functor are exact, so their unit passes to the derived categories. This argument does not require a splitting of the cohomology of the source. The lower arrow has cone $N_D[-1]$ because the block quotient is free at every partition. Completing the square to a morphism of triangles gives $g:G^\bullet\to N_D[-1]$. To extend $g$ along $G^\bullet\hookrightarrow T_1^\bullet$ the obstruction lies in
$\Hom_{\rm D}(Q^\bullet[-1],N_D[-1])=0$
by Lemma~\ref{lem:diff317}. Finally include $E_d^\bullet(N)$
in $T_1^\bullet$ as functions of $y_1$ alone. We obtain
\[
             E_d^\bullet(N)\longrightarrow N_D[-1].
\]
Its action on degree one is multiplication by $m$. In fact
the difference of the linear function belonging to $v\in M$
is the linear function of $y_1$ belonging to the image of
$v$ in $N$. The map $M\to N$ is surjective at each partition.

Here is a chain-level check. Resolve $N_D$ by injectives $I^{\ge0}$ and put $J=I^\bullet[-1]$. Represent the composite from $E_d^\bullet(M)$ to $N_D[-1]$ by a cochain map to $J$. Its restriction to $E_d^\bullet(L)$ is null-homotopic by the square, since $J$ is bounded below and injective termwise. Extend that homotopy degree by degree and subtract its coboundary. The resulting map descends strictly to $G^\bullet$. Extend this map termwise to a graded map $u:T_1^\bullet\to J$. The defect $d_Ju-ud_{T_1}$ factors through a closed degree-one element of $\Hom^\bullet(Q^\bullet,J)$. Its class belongs to
\[
 H^1\Hom^\bullet(Q^\bullet,J^\bullet)
   =\Hom_{\mathrm D}(Q^\bullet,N_D)=0.
\]
Subtract a degree-zero primitive pulled back from $Q^\bullet$ to correct $u$. On linear cycles the homotopy correction from $E_d^\bullet(M)$ is zero because $J^0=0$, and the second correction vanishes on $G^\bullet$. This verifies the scalar even when $m$ is a zero divisor.

\emph{An ordinary map on functions of one variable.}
For $q\ge2$ the diagram $E_d^q(N)$ itself satisfies
Lemma~\ref{lem:blocks317}, this time by treating the $q$
positions as independent pointed-set arguments. Hence
$\operatorname{Ext}^{q-1}(E_d^q(N),N_D)=0$ for $2\le q\le d$.
Let $F$ be the subcomplex starting in degree two. Each term $E_d^q(N)[-q]$ in its finite filtration has zero derived Hom to $N_D[-1]$ by the displayed vanishing. Hence the map factors through the quotient $E_d^1(N)[-1]$. Full faithfulness of the shifted heart gives an ordinary diagram map
\[
                           H:E_d^1(N)\to N_D
\]
acting on linear functions by $m$.

\emph{Merging two blocks.}
At a partition with just two nonbase blocks write $z,w$ for
the two coordinate functions. Sending either block into the
base block shows that $H$ kills every polynomial of degree
at most $d$ vanishing on both axes. In fact the two maps
on the target are the two coordinate projections.
Merging the two blocks then shows that on a partition with
one nonbase block $H$ kills all products $P(z)Q(z)$ of
normalized integral-valued polynomials of total degree at
most $d$, by applying it first to $P(z)Q(w)$. We may use
any fixed such merger.

For $1\le k\le d$ use
\[
 k\binom zk=z\binom{z-1}{k-1}
   =(-1)^{k-1}z+
        z\left(\binom{z-1}{k-1}-(-1)^{k-1}\right).
\]
The last product is killed by $H$. Identifying the target
with $D$ in the basis of its one nonbase block gives
\[
                   kH\left(\binom zk\right)=(-1)^{k-1}m.
\]
Thus $m$ belongs to every $kD$, whose intersection is
$\mathcal L(d)D$. This calculation does not divide by a
nonunit in the coefficient ring.
\end{proof}
\paragraph{An independent denominator check.}
Write $h_k=H(\binom zk)$ in the coordinate of the single nonbase block. The merger also gives
\[
  0=H\left(z\binom z{k-1}\right)=k h_k+(k-1)h_{k-1},
                     \qquad 2\le k\le d,
\]
by counting whether a distinguished element lies in a chosen subset. Since $h_1=m$, induction gives the same equations for $kh_k$. If $D=R/p^a$, the intersection of the ideals $kD$ is $p^{\min(a,\lfloor\log_p d\rfloor)}D$. For $D=R$ omit the minimum with $a$. In particular knowing only the set of prime divisors would not suffice.

\paragraph{Sharpness for truncated cochains.}
Conversely every $m\in\mathcal L(d)D$ occurs for $E_d^\bullet(L)$. On a free lattice $U$ take the differential at zero of a one-variable polynomial on $U^\vee$ and multiply by $\mathcal L(d)$ before reduction. In binomial coordinates the derivative of $\binom zk$ at zero is $(-1)^{k-1}/k$, and terms involving two different coordinates with positive exponents have zero differential. Thus the scaled derivative is integral, and the chain rule makes it natural for every lattice map. It defines a cochain map to $U_D[-1]$ by setting the other components to zero since $E_d^0=0$. Scaling over $D$ gives the assertion, without lifting a quotient by a nonunit. This proves exactness for the truncated test. It does not extend the derivative to arbitrary continuous cochains.

\section{Scalar descent and the cyclic case}

\label{sec:scalar}
We now turn the divisibility test into an obstruction for curves. Suppose that $[m]$ factors through a product of Jacobians on a very general fiber. We must carry the same $m$ to the boundary. Multiplying it by the degree of an alteration could erase precisely the prime power we want to detect. Lemma~\ref{sp} lets us fix the class before specializing, and Lemma~\ref{lem:local317} explains how to retain its coefficient. Theorem~\ref{thm:hyp317} applies these steps to a hyperelliptic degeneration.
\begin{lemma}[Specialization of a specified class]\label{sp}
On a smooth connected algebraic base supporting a projective abelian scheme, a flat integral class of curves algebraic at a very general point is algebraic throughout. The same holds for a specified mixed entry on a product.
\end{lemma}
\begin{proof}
Fix a relative projective embedding. For each pair of Hilbert polynomials of degree one take the fiber product over the base of the corresponding relative Hilbert schemes. These parameter spaces are proper over the base. Use the difference of the fundamental one-cycles of the two universal subschemes, with generic lengths as multiplicities. Embedded points do not contribute. This description includes all integral one-cycles: effective sums can alternatively be parametrized by finite products of these Hilbert schemes, using one factor for each summand with repetitions.

The class in the pulled-back integral local system is locally constant on each connected component. To check this, join points by chains of curves and pass to the normalizations of the reduced curves in the parameter space. Over a smooth parameter curve the ambient total space is smooth. Flatness makes the parameter of a fiber a nonzerodivisor on each universal subscheme. Intersecting its top-dimensional cycle with the fiber gives the fundamental one-cycle of the fiber, by the Cartier divisor specialization formula \cite[Sections 2.3 and 19.1--19.2]{Ful}. Thus the fiber classes are restrictions of a single integral class on the total space, and agree by parallel transport. This also treats reducible parameter spaces by comparing at the intersection points.

There are only countably many proper closed images of components to exclude. A component on which the specified equality holds above a remaining point maps onto the base. For a mixed entry set the individual components to zero by Lemma~\ref{mix}. For a flat rational class first check integrality at one point. A section integral there is integral everywhere since parallel transport preserves the lattice. Clearing a denominator in the cycle group would not prove this assertion.

\end{proof}

\begin{lemma}[Scalar descent]\label{lem:local317}
Let a principally polarized abelian scheme on a smooth quasi-projective complex open have a simple normal crossing filling with a zero-dimensional stratum. Assume unipotent monodromy on the local punctured polydisc. Write $U$ for its diagram of saturated weight-zero first cohomology lattices, indexed by nonempty sets of boundary branches with arrows given by inclusion. If $[m]$ factors through Jacobians on a very general fiber, there is a derived map
\[
 C_p(U\otimes\ZZ_p)\longrightarrow (U\otimes\ZZ_p)[-1]
 \quad\text{inducing }m\text{ on }H^1 .
\]
\end{lemma}
\begin{proof}
We use an algebraic snc filling and work at the indicated zero-stratum. If the branch set is empty the diagram is empty. Otherwise there are $n=\dim B_{\rm base}$ branches. Work on its connected component, shrinking and taking an \'etale neighborhood so that the boundary strata are indexed by the nonempty subsets of the local branches. We give a one-curve construction and descend the actual degree-one map.

\paragraph{A single smooth curve retaining the integer.}
Write $A$ for a very general fiber. The case $m=0$ is immediate. Otherwise choose maps $f_i,h_i:J_{C_i}\to A$ from smooth pointed curves with
$\sum f_i h_i^\dagger=[m]$. Indeed the two maps in the given factorization have these components after taking the adjoint of the first. Compose with the Abel maps to get pairs of maps on $C_i$.

Take $W=A\times A\times\mathbb P^3$ and embed each curve using this pair and an auxiliary embedding into $\mathbb P^3$. Such embeddings exist by general projection from a sufficiently positive embedding (the secant and tangent locus has dimension at most three). Move their last coordinates independently by general projectivities so that their images there are pairwise disjoint, by the dimension count $1+1<3$. Thus their union $Z$ is smooth. Let $P$ be a very ample exterior product on $W$ and $b=\dim W$. There is a smooth connected complete-intersection surface $F$ containing $Z$ cut out by $b-2$ members of $|P^t|$ for large $t$. Indeed $\mathcal I_Z P^t$ is globally generated.

Along $Z$ the differentials generate a conormal bundle of rank $b-1$ after twisting. At a fixed point the rank-drop condition on the $b-2$ sections has codimension two, so a general tuple avoids it on the curve. Off $Z$ use Bertini, and connectedness follows by successive ample sections. Now $Z$ is Cartier on $F$. A general member $C$ of the linear system of $\mathcal O_F(Z)\otimes P^k|_F$ is smooth and connected for $k$ sufficiently large. In $W$ its class is
\[
 [C]=[Z]+k t^{b-2}c_1(P)^{b-1}.
\]
The second term has only even degrees in each of the two abelian factors. Hence its pushforward has zero mixed component. By Lemma~\ref{mix} the projections of this one curve induce maps $f,h:J_C\to A$ with $fh^\dagger=[m]$ exactly. This variant of the smoothing argument in \cite[Lemma 2.12]{EGS315} works also in dimension one. It requires no positivity or invertibility of $m$.

\paragraph{One alteration, with degree one on the generic curve.}
Use the relative product over the smooth open. The smooth connected curve loci in the countably many relative Hilbert schemes carry the equation on homology as a locally constant condition by smooth proper base change. Here the auxiliary projective embedding need only be chosen on a dense open, where a power of the polarization is represented by a relatively very ample bundle. A connected component satisfying the equation dominates: otherwise the closures of the images of all such components would form a countable union of proper closed subsets. A closed point of its generic fiber gives the pair of maps over a finite extension of the base function field. Take a proper model of that extension over the filling. The only curve data needed subsequently are the smooth generic curve and its maps on a dense open. The two degrees in this step must be distinguished: replacing the curve itself by a cover of degree $e$ could replace $m$ by $em$.

Here are details of the reduction used in \cite[proof of Theorem 4.1]{EGS315}. Take the closure of the generic curve in a projective space over the new base and, after a finite extension if necessary, mark a rational point of the generic curve over that extension. Use its closure as the marked subset. The total space is taken integral, the base integral, and the map proper of relative dimension one generically. Use \cite[Situation 2.1 and Theorem 2.4(i),(ii),(vii)(b)]{DJ97} with trivial group. The generic curve is smooth and geometrically integral, so the chosen normalization of a generic component gives the very same curve after field extension. The inverse image of the marked generic point is nonempty. Thus (ii) supplies a smooth section of the projective semistable family.

We can now start at \cite[5.15]{DJ96} with this section as the new marked subset and empty vertical divisor. In 5.16 extra sections are obtained by base alteration. The repeated step 5.13 gives an \emph{isomorphism} of pointed curves on a dense open after that base change. Step 5.14 extends this isomorphism as a morphism, so only special fibers can acquire exceptional components. The resulting components are smooth by 5.16, and the last base alterations in 5.17 split the nodes and components. We thus use the construction of \cite[Theorem 5.8]{DJ96}: an arbitrary alteration of the total space would not suffice. At each stage the generic curve over the new function field is the scalar extension of the original one. Its two maps spread over a common dense open.

Resolve the new base together with the reduced inverse boundary and the discriminant in characteristic zero. Splitness and the section persist under base change. Apply \cite[Proposition 3.6]{DJ96} to the split family over this regular base with normal crossings divisor. The modification is centered in the singular locus of the total space, hence misses the smooth section and the smooth generic fiber. Denote the resulting proper surjective generically finite base map by $\tau$. Its boundary $D'$ is the reduced inverse of the original boundary $D$. The other discriminant components are not added to $D'$. On the common smooth open the two cohomology arrows are
\[
 H^1(A,\ZZ)\xrightarrow{f^*} H^1(C,\ZZ)
       \xrightarrow{(h^\dagger)^*}H^1(A,\ZZ).
\]
The adjoint is integral by unimodularity. The composite is $m$ by pullback alone: there is no trace along $\tau$. We extend only the maps of integral local systems over the common smooth locus. Indeed the fundamental group of a dense Zariski open surjects onto that of the smooth base, so the intertwining equation persists. The equality of the composite with multiplication by $m$ extends by the same argument.

\paragraph{The integral diagram.}
Localize at the chosen deepest point as in \cite[proof of Theorem 4.1, pp.~36--38]{EGS315}. To see why connectedness is available, apply Stein factorization to each closed stratum over the base. Over a strict henselization the finite factors split according to their points over the closed point. The resulting open and closed decompositions descend to a common \'etale neighborhood since there are finitely many strata. Discard pieces missing the fiber by properness. After this localization each remaining connected closed stratum meets the fiber in a connected set. We use an affine neighborhood with the original branches principal, all original intersections smooth connected and just one deepest point. If the altered space separates, retain a dominating connected component. Its image is closed and dense. The open and closed stratum decompositions restrict to it. At a point of the inverse boundary the support of each pulled-back local equation is a union of boundary branches, so its set of vanishing indices is constant along each open stratum. Write $P$ for the nonempty subsets of the original branches and $J$ for the connected altered boundary strata ordered by reverse inclusion. The map $q:J\to P$ sends a stratum to the set of branches containing its image.

Write $V$ for the first cohomology diagram of the dual graphs of the split fibers rooted at the section. We claim that there are integral maps
\[
 q^*U\xrightarrow{\alpha}V\xrightarrow{\beta}q^*U,\qquad \beta\alpha=m.
\]
Use points of open strata away from extra discriminant components. In local boundary coordinates $\tau^*t_i$ is a unit times a monomial in the new coordinates. The logarithm along a positive transverse arc is the sum of the original commuting logarithms with strictly positive weights exactly on the face $q(j)$. The monodromy cone theorem \cite[Theorem 3.3]{CK} applies to the polarized weight-one variation with unipotent local monodromies, on each open face separately. For the square-zero logarithms, $W_0$ over $\QQ$ is the image of a positive combination. Since this image is constant in the open face, it contains each individual image by subtracting two combinations differing only in that coefficient. The reverse containment in the sum is immediate. In the nodal application below this follows directly from a sum of positive rank-one forms: its kernel is the intersection of the individual kernels. The integral part is the intersection of the rational space with the lattice, not the image of the integral logarithm. For instance a ramification index $p$ can multiply the latter by $p$ while leaving the former unchanged.

For the curve, orient the necks in a nearby smoothing. Their waist circles give the edge covectors, modulo the boundary relations of the punctured components. Every graph cycle lifts to a closed transverse path by joining the prescribed endpoints on the connected components. Evaluation against these paths proves both that there are no further relations and that the edge lattice is primitive. The image of the rational logarithm is this span by Picard--Lefschetz and positivity of the smoothing orders. This identifies the saturated part with $H^1$ of the graph, in agreement with \cite[Proposition 5.12]{Survey} by duality. Partial smoothing contracts the smoothed edges and leaves the surviving covectors unchanged, exactly the pullback on graph cohomology.

Both integral arrows intertwine the transverse monodromies, hence the rational logarithms. An integral map preserving rational subspaces carries their intersections with the lattices into one another. Thus taking saturations preserves the composite $m$ without choosing integral lifts of any logarithm. We verify that they define maps of diagrams.

\paragraph{A strict diagram of rooted contractions.}
Here are details of the path independence needed in this argument. Denote a connected closed stratum by $Z_j$ and remove the other boundary branches and the additional discriminant divisors to obtain $Z_j^\circ$. These opens are nonempty by normal crossings. A node of the curve has local equation $xy=s$, with $s$ a local parameter of a discriminant branch, up to a unit. Indeed the nodal equation is $xy=f$ and smoothness of the total space forces $df\ne0$ at the node. On $Z_j^\circ$ each persistent node is therefore locally a section, and their union is finite \'etale by properness and the local equation. Separating both branches at these sections gives the simultaneous normalization over the stratum. This can be checked in the model $xy=0$, and normalization glues by uniqueness. Its components in the fibers form another finite \'etale set by smooth proper Stein factorization.

Splitness in \cite[2.22]{DJ96} includes the scheme-theoretic generic point of $Z_j^\circ$. The node and component sets thus split there. Since the stratum is normal and connected, these finite \'etale sets are constant on it. The two ends of a node are distinguished by distinct components, as each component is smooth. This also makes the flags of the graph constant. Merely checking splitness at closed complex points would not establish this. The marked section, being in the smooth locus, selects one of the constant vertices.

For $j\le k$, near a point of $Z_k^\circ$ move to $Z_j^\circ$ by turning on the parameters absent from $j$. On $G_k$ identify vertices joined by the edges that smooth and delete those edges, including edges of cycles in the smoothed subgraph. A surviving edge keeps its two flags with endpoints mapped to the resulting components. This is the graph of the nearby fiber: remove small disjoint node neighborhoods, trivialize the remaining compact surfaces with boundary locally, and glue cylinders at the smoothed nodes. The root maps to the component containing the same section. With the preceding constant labels the incidence map is locally constant on $Z_k^\circ$, since the nearby open face of a small polydisc is connected. Hence it is independent of the chosen point.

For $j\le k\le l$ compare both maps near a point of $Z_l^\circ$ in a single polydisc. The equivalence relation generated by the two successive sets of smoothed edges is that generated by their union. Each persistent flag has the same label along both routes. Realizing each edge as the unit interval with its two specified ends, use the affine identification on surviving intervals and constant maps on contracted ones. This proves equality of the rooted maps, including on intervals, before applying any cochain functor.

\paragraph{Compatibility of the two integral arrows.}
Work above a small coordinate polydisc at the original deepest point. For each $Z_j$ take the connected component of its intersection with the inverse polydisc containing its intersection with the central fiber. The latter is nonempty and connected by the localization above. If $j\le k$, the chosen component for $k$ lies in that for $j$, as it is connected and meets the same central fiber. Deleting the other divisors inside each chosen component leaves it path connected, since they are proper complex analytic subsets of a connected manifold.

Along paths in these open pieces compare nearby smooth fibers in overlapping punctured polydiscs. On the curve side the oriented waists are transported according to the labeled flags. A change of a local normal direction may twist a cylinder, but fixes the oriented waist class. On the abelian side the original logarithms have pairwise zero products: polarize the square-zero relation for all positive integral combinations on first cohomology. Thus the original local monodromy fixes their image sum pointwise, including its saturated lattice. Both restricted local systems consequently have path-independent identifications. To compare an incidence use a single nearby smooth fiber in the polydisc at the deeper face. The shallower sublattice is generated on the curve side by the surviving coedges, and on the abelian side is the saturated space for the smaller cone. Both arrows are restrictions of the same two homomorphisms on that smooth fiber. In particular, writing $c:G_k\to G_j$ for contraction and $u:U_{qj}\to U_{qk}$ for inclusion, we have
\[
        c^*\alpha_j=\alpha_k u,\qquad
        \beta_k c^*=u\beta_j .
\]
No trivialization of the entire first cohomology along a stratum is required. This establishes the two diagram maps used below, in the setting of \cite[(4.1)--(4.3)]{EGS315}.

\paragraph{Only a degree-one projection is needed.}
For a connected rooted graph $G$ there is a natural derived map
\[
          C_p(H^1(G,R))\longrightarrow H^1(G,R)[-1],
          \qquad R=\ZZ_p ,
\]
inducing the identity in degree one. Here and below naturality is at the level of the whole diagram. We give a short alternative to invoking full rooted graph formality. Restrict continuous cochains along $H_1(G,\ZZ)\to H_1(G,\ZZ)\otimes R$, then pull back along the abelianization of the based fundamental group. In degree one this is the usual identification of continuous additive functionals with integral-lattice functionals valued in $R$.

Group cochains of the based group are cochains of its nerve. Inclusion of the root group in the fundamental groupoid induces a natural quasi-isomorphism from groupoid cochains to these group cochains since the graph is connected. Invert this arrow in the derived category of diagrams. The map from the singular simplicial set to the nerve of the fundamental groupoid, taking an ordered simplex to its consecutive edge paths, gives pullback to singular cochains. On $H^1$ it evaluates a functional on the class of a loop. Finally project to $\tau_{\ge1}$, canonically isomorphic to $H^1[-1]$ because a graph has no higher cohomology. All maps used before inversion commute with rooted contractions. No compatible system of spanning trees is needed.

Set $K=C_p(U\otimes R)$ and $B=(U\otimes R)[-1]$. Apply $C_p$ to $\alpha_R$, the preceding projection to the graph, and $\beta_R[-1]$ in succession. This gives $\rho':q^*K\to q^*B$. For the inclusion $i:B\to K$ of linear cochains, $\rho'q^*i=m\,1_{q^*B}$ since the shifted heart embeds fully faithfully. The complexes are bounded in cohomology by \cite[Proposition 3.10]{EGS315}. Alternatively the continuous bar computation resolves the trivial module over $R[[T_1,\ldots,T_b]]$ by the Koszul complex on the group generators minus one, giving exterior powers in degrees at most $b=\operatorname{rank}U$ objectwise.

\paragraph{The relative class used for descent.}
We give the details over $\CC$ of the virtual section input of \cite[Theorem 1.12 and Corollary 5.3]{EGS315}, using flags on the source. Let $S$ be the branch set of size $n=\dim B_{\rm base}$ and put $J_T=\{j:qj\subseteq T\}$ for $T\subseteq S$. Write $|J|$ for the order complex. We need an integral relative $(n-1)$-cycle on
\[
             (|J|,\ \bigcup_{T\subsetneq S}|J_T|)
\]
of degree one over the oriented simplex on $S$. Choose any color $c(j)\in qj$. Colors give a simplicial map to the simplex, homotopic as a map of pairs to the map of face barycenters: on a flag both maps land in the face of its last vertex and the straight homotopy stays there.

Apply \cite[Corollary 5.3]{EGS315}. Both bases are smooth of dimension $n$, $\tau$ is proper, surjective and generically finite, and $D'=(\tau^{-1}D)_{\rm red}$. The connected intersections on the original base give precisely the simplex. Under the barycentric map $f=|q|$, the support of the image of an interior point of a flag is the largest face in the image flag. Thus the inverse boundary is exactly the union displayed above, even when vertices coincide. The corollary supplies $\xi$ with $f_*\xi=[\Delta,\partial\Delta]$ over $\ZZ$, where $\Delta$ is the simplex. The coefficient is one even if $p\mid\deg\tau$. The color map need only preserve the pair. Its inverse boundary may be larger.

\paragraph{Descent by detecting an obstruction.}
Here is a first proof, using the splitting in \cite[proof of Theorem 6.1, Steps 1--2]{EGS315}. We explain why it applies to a specified scalar. Realize a covariant diagram on $P$ as a sheaf on the simplex $Y$ by inverse image along the carrier map to the face poset with upward opens. This exact functor is fully faithful on bounded derived categories of diagrams with finitely generated cohomology. Indeed the representable $P_A$ becomes the constant $R$-sheaf extended by zero from the open star $O_A$ where all coordinates in $A$ are positive. Derived Hom from it to the realization of $P_T$ computes
\[
 R\Gamma(O_A,O_A\setminus O_T;R).
\]
The star is contractible. If $T\not\subseteq A$, its complement of $O_T$ contracts to the barycenter of $A$ by straight segments, since a missing coordinate of $T$ stays zero. Otherwise the complement is empty. This gives exactly $P_T(A)$ in degree zero, with the canonical comparison. The representables generate by the finite flag resolution and finite free resolutions over $R$. On $|J|$ the last-vertex map is continuous for upward opens and commutes with the carrier map via $q$. Thus realization of restriction is ordinary inverse image under $f$.

In the triangle $B\xrightarrow{i}K\to D_0\to B[1]$, write $\delta:D_0[-1]\to B$ for the preceding arrow. Extending $m\,1_B$ across $i$ is equivalent to $m\delta=0$. This vanishes upstairs by $\rho'$. On sheaves the relative class above gives a retraction $t:Rf_*R_{|J|}\to R_Y$ of the unit by the cited Step 1. Here $f$ is proper between finite polyhedra and $Y$ is an oriented simplex with boundary. The projection formula gives the natural retraction $1\otimes t$ on every bounded complex in question. Thus a morphism killed by $f^{-1}$ is zero by composing its pushed-forward pullback with the unit and retraction. Full faithfulness downstairs gives $m\delta=0$ in diagrams. Any extension has the required action since $H^1(i)$ is an isomorphism. This argument uses no inverse of $m$.

\paragraph{A chain transfer with prescribed endpoints.}
We give a second proof from the same relative class, now entirely on finite posets. Fix an order on $S$ and let $[T:F]$ denote oriented facet incidence. Choose simplicial chains $C_T$ of dimension $|T|-1$ on $|J_T|$ satisfying
\[
              \partial C_T=\sum_{F\text{ facet of }T}[T:F] C_F
              \qquad (|T|\ge2).
\]
Start with the representative $C_S$ above and descend by size. First split its boundary over the facets. At each further step the list of boundaries already has alternating sum zero by $\partial^2=0$ and the preceding identities. The augmented alternating complex of the facet cover is exact on each simplicial chain group: a flag belongs to the faces containing the image of its last vertex, so its coefficient complex is the augmented simplex on the missing vertices. For a flag with no missing vertex the first boundary coefficient is zero by relativity. This gives the required simultaneous choices, including on overlaps. Under the color map $C_T$ goes to the oriented face $T$ for every $T$: this holds at the top by degree and follows downwards by comparing the coefficients of the different facets.

For $\varnothing\ne A_0\subseteq T$ let $p_0=|A_0|-1$ and let $\phi_{A_0}$ be the color pullback of the oriented elementary cochain of $A_0$. Form $\lambda_{A_0,T}$ by evaluating this cochain on the first $p_0+1$ vertices of each flag of $C_T$ and retaining the suffix starting at vertex $p_0$ (numbering from zero). This is a chain of degree $|T|-|A_0|$. Every retained flag $j_0<\cdots<j_b$ satisfies
\[
         A_0\subseteq qj_0\subseteq qj_b\subseteq T .
\]
In particular the augmentation of $\lambda_{T,T}$ is one. For $A_0\ne T$, the front-face cap identity gives
\begin{align*}
 \partial\lambda_{A_0,T}=(-1)^{p_0}\bigg(
 &\sum_{F\lessdot T,\ A_0\subseteq F}[T:F]\lambda_{A_0,F}\\
 &-\sum_{A_0\lessdot A'\subseteq T}[A':A_0]\lambda_{A',T}\bigg),
\end{align*}
where $\lessdot$ denotes a cover relation. Indeed applying the boundary to a suffix cancels the faces after the shared vertex in the capped boundary, leaving the coboundary of the prefix with the indicated minus sign.

Here is the homological justification for transferring a derived map with these chains. For a diagram $X_1$ of free modules on $P$, use in homological degree $b$ the sum of
\[
       P_T\otimes X_1(A_0),\quad |T|-|A_0|=b,
       \qquad P_T(F)=R\,1_{T\subseteq F}.
\]
Use the two signed sums just displayed for the differential, with inclusions of representables for shrinking $T$ and the coefficient maps for enlarging $A_0$. This squares to zero by the two incidence identities and the change of parity of $p_0$. Augment the diagonal terms by the structure maps. At $F$, filter by decreasing lower-end size (subcomplexes $|A_0|\ge j$). For fixed $A_0\subsetneq F$ the graded complex is, up to signs and shift, the augmented simplex chains on $F\setminus A_0$, hence acyclic. Only $A_0=F$ remains. This proves the resolution assertion.

Use the ordinary flag resolution on $J$, with free representable at the last vertex tensored with the coefficient at the first. A cochain representing a map upstairs has, on each flag, a component from $X_1(qj_0)$ to the target at $qj_b$. To get the component at $(A_0,T)$, sum over $\lambda_{A_0,T}$, precomposing from $A_0$ and postcomposing to $T$. The endpoint inequalities allow exactly these operations. In the bar differential deletion of an endpoint is accompanied by the corresponding structure map, so the cap identity proves commutation with differentials, also after totalization with internal complexes.

Use a bounded-above projective replacement downstairs. Both total resolutions are bounded above with projective terms: after restriction the values are still free, and the flag resolution tensors them with representables upstairs. We do not assume restriction preserves projective diagrams.

\paragraph{Checking the transfer on derived representatives.}
Write the replacement as $X^\bullet\to K$ downstairs. Both the interval resolution of $X^\bullet$ and the flag resolution of $q^*X^\bullet$ totalize with differential $\partial+(-1)^b d_X$ in resolution degree $b$. For a map $f$ of total degree $s$, the Hom differential is $d_B f-(-1)^s f d_{\rm tot}$, using the pulled-back target upstairs. The summation rule preserves $b$ and commutes with internal differentials by naturality.

For the boundary part, each deleted interior vertex has identical endpoint maps on both sides. For a deleted first or last vertex the extra structure map composes with the pre- or postcomposition already present, giving the endpoint map of the shortened flag. Collecting coefficients now gives exactly the two facet sums in the cap identity. Hence the rule sends homotopies to homotopies.

A vertex with $qj=T$ yields a section of the evaluated flag augmentation by putting $X^\bullet(T)$ in the degree-zero summand at $j$. All such sections induce the inverse of the augmentation on cohomology. Since the diagonal chain has augmentation one, this proves that the scalar is unchanged even if its coefficients have mixed signs or $q$ collapses flags. No functorial choice of a lift of each face is postulated.

A further check is available on maps already defined downstairs. Use the above projective replacement and represent such a map by a genuine cochain map $X^\bullet\to B$. After restriction and precomposition with the flag augmentation its components in positive resolution degree are zero. Transfer still gives zero there. On $(T,T)$ the original component is recovered because the weights sum to one. Thus the transferred representative is exactly the original map precomposed with the interval augmentation. This check uses only the relative integral class and does not require a continuous section of the alteration or surjectivity of restriction on derived Hom.

\end{proof}

\begin{theorem}[Exact level on the hyperelliptic locus]
\label{thm:hyp317}
Let $N>1$ and put $D_N=\max_{p^a\Vert N}p^a$.
For every $g\ge4^{D_N}-1$, a very general complex
hyperelliptic Jacobian $J$ of genus $g$ admits a free
Lagrangian $H\subset J[N]$ such that the principally
polarized quotient $B=J/H$ satisfies
\[
  \operatorname{End}(B)=\ZZ,\qquad s_B=d_B=N,\qquad
  \mathcal D(B^k)
       \simeq(\ZZ/N\ZZ)^{\oplus\binom{k+1}{2}}
                      \quad (k\ge1).
\]
The same $J$ can be used for any finite list of such levels
subject to the corresponding bounds, with separate choices
of the subgroups.
\end{theorem}

\begin{proof}
\emph{Independent nodes.}
Choose distinct complex numbers $a_1,\ldots,a_g,b,c$ and
consider
\[
       y^2=(x-b)(x-c)\prod_{i=1}^g((x-a_i)^2-t_i).
\]
At the origin the normalization is rational, with $g$
ordinary nodes before normalization. Each $t_i$ is a
smoothing parameter up to a unit, as seen by taking a
local square root of the other factors. The vanishing
loops $e_i$ are disjoint and span a primitive Lagrangian
in integral homology. Indeed cutting along them leaves a
connected sphere with $2g$ boundary circles, and paths
between the two sides of a cut give integral duals.
Complete the $e_i$ to a symplectic basis $e_i,f_i$.
Picard--Lefschetz monodromy around $t_i=0$ is a
transvection with image line generated by $e_i$ after
subtracting the identity. Throughout we identify homology
with first cohomology by the principal polarization. This
intertwines monodromy.

After $t_i=u_i^N$ each transvection $1+T_i$ becomes $1+NT_i$ since $T_i^2=0$. This kills monodromy on $N$-torsion and preserves the rational image lines. Remove the other discriminant components, take symplectic level markings over the smooth locus and normalize the base in this finite \etale{} cover. Over a small punctured polydisc the cover is trivial, so the normalization locally consists of copies of the polydisc. The chosen lift thus has a smooth algebraic neighborhood with snc boundary as in Lemma~\ref{lem:local317}. For the quotient below use its own principal polarization to identify cohomology with homology, and the quotient map to identify rational homologies. The saturated lattice at $S$ is then the intersection of the enlarged lattice with the rational span of $e_i$ for $i\in S$ \cite[Definition~1.10]{EGS315}. This intersection commutes with completion, being the kernel of the map to the complementary rational coordinates.

\emph{A finite module in the vanishing lattice.}
Work independently at each $p^a\Vert N$. Set $d=p^a$,
$n=2d$, $R=\ZZ_p$ and $D=R/p^aR$. Among the $g$ vanishing
coordinates label $2^n-1$ of them by the nonempty subsets
$I\subseteq\{1,\ldots,n\}$. Define a split injection
\[
      F:R^n\longrightarrow R^g,\qquad
                F(x)_I=\sum_{i\in I}x_i ,
\]
zero on unused coordinates. The singleton projection
$P$ is a left inverse. Let $C$ be the image modulo $p^a$.
In the two halves of the symplectic basis choose
\[
              H_p=C\oplus C^\circ ,
\]
where $C^\circ$ is its dot-product annihilator in the dual half. The splitting $PF=1$ gives free summands of ranks $n,g-n$ and $C^{\circ\circ}=C$. Thus $H_p$ is its own symplectic annihilator, also at two. Different primes may reuse the same nodes since $2^n-1\le g$ and the prescriptions are on distinct primary parts. In the single marking set $H=\bigoplus_{p\mid N}H_p$. By the Chinese remainder theorem it is free of rank $g$ over $\ZZ/N$. Identifying torsion by division by the level, the preimage of $H$ in $N^{-1}H_1(J,\ZZ)$ is self-dual for $N$ times the original form by the annihilator equality. Hence $j:J\to B$ has $j^*\Theta_B=N\lambda_J$ (the elementary descent of this polarization on a marked family is detailed in Section~\ref{sec:assembly} and uses no realization statement). At $p$ the other primary parts disappear. The two halves enlarge independently, so on the first half
\[
             \Lambda'=R^g+p^{-a}F(R^n),\qquad
                    U(S)=\Lambda'\cap\QQ_p^S .
\]

\emph{Recovering the partition diagram.}
For a partition $\pi$ of $\{0,\ldots,n\}$ let $S(\pi)$
consist of those labels $I$ which are not unions of blocks
of $\pi$. These sets increase under coarsening and are
nonempty for every nondiscrete partition. On the discrete
partition take the zero lattice. We claim there are diagram
maps
\[
       L\xrightarrow{\ \alpha\ } U(S(-))
          \xrightarrow{\ \beta\ } L_D,\qquad
              \alpha(x)=p^{-a}F(x),\qquad
              \beta(y)=P(p^ay)\bmod p^a .
\]
For $x\in L(\pi)$ each nonbase block sum vanishes, and so does every sum over a union of these blocks. Conversely $p^ay$ reduces to $F(z)$ for a unique $z\in D^n$ read off by $P$. Each nonbase block is itself an excluded label, so its sum on $z$ vanishes. The block quotient is free, hence $z\in L_D(\pi)$. Both formulas are independent of the face and their composite is reduction.

In fact every natural $R$-linear arrow $U(S(-))\to L$ is zero. At the top face restrict any natural map to $L$ to the standard lattice on the labeled coordinates. For the partition with sole nonbase block $I$, the sum of rows indexed by $I$ must be supported on column $I$. Singletons restrict row $i$ to column $\{i\}$. Applying the same condition to $\{i,j\}$ forces both rows to vanish. The labeled lattice has finite index in the top lattice, so the top map is zero by torsion-freeness. Each $L(\pi)$ embeds in the top value. The finite target avoids this obstruction.

\paragraph{Specializing a fixed scalar.}
Let $W$ parametrize squarefree monic polynomials of degree $2g+2$. Our smooth family is pulled back from the double covers over $W$, completed at infinity. Use the connected component $Z$ of the symplectic marking cover of $W$ through our marking. It is smooth, irreducible and finite \etale{} surjective over $W$. The connected marked smoothing base maps to $Z$. Fix $H$ on $Z$ before testing any integer.

For each $m$ the mixed class of $[m]$ with zero axis terms is a flat integral section on the quotient square. By Lemmas~\ref{mix} and~\ref{sp} its algebraicity locus is all of $Z$ or is contained in a countable union of proper closed subsets. Exclude all the latter sets for all $m$ at once. Any factorization at a remaining point now gives algebraicity of that same class throughout the marked smoothing family, even if its image in $Z$ is not dense.

\paragraph{The coefficient transition.}
Apply Lemma~\ref{lem:local317} there and restrict to the nonempty faces indexed by nondiscrete partitions. Writing $U_R=U(S(-))$ in the local $p$-adic coordinates above gives the composite
\[
 E_d^\bullet(L)\longrightarrow C_p(L)
 \xrightarrow{C_p(\alpha)} C_p(U_R)
 \xrightarrow{\rho} U_R[-1]
 \xrightarrow{\beta[-1]} L_D[-1].
\]
These are derived $R$-diagram maps. Only the last target has finite coefficients. Since $H^1(\rho)$ is multiplication by $m$, no division in $D$ is involved. Extend the composite by zero at the discrete partition, exactly since the inclusion is upward closed. Its endpoints become the required diagrams since $E_d^\bullet(0)=L_D(\mathrm{disc})=0$. On linear classes the map is
\[
       x\longmapsto P(p^a m p^{-a} F(x))\bmod p^a
                      =m x\bmod p^a .
\]
By Theorem~\ref{thm:cech317}, $m\bmod p^a$ belongs to $\mathcal L(d)D=0$ for $d=p^a$. Testing just modulo $p$ would miss $m=p^{a-1}$ for $a>1$. The same marked quotient was used at every prime, so $N\mid m$.

\paragraph{Forgetting the parameters.}
Include also the exceptional loci for the generic Hodge group. Indeed the lifts of consecutive arcs among $2g+1$ real branch points give a basis with alternating chain matrix of determinant one. Their twist logarithms are nonzero multiples of the corresponding squares. Brackets give adjacent symmetric products and then all products by induction along the chain. Finite marking preserves the connected closure. Thus the generic Hodge group is symplectic by \cite{A}, with exceptions in countably many proper closed sets by \cite{CDK}.

Each exception has proper closed image in $W$ by finiteness and irreducibility. Pull back to ordered roots. After normalizing three points the fibers of the map to ordered configurations modulo projectivities are nonempty opens of $\mathrm{PGL}_2$. For each exception the image of its complement contains a dense open by constructibility. Over their intersection each fiber avoids all exceptions at some point, since an irreducible complex variety is not a countable union of proper closed subsets. Pass to the finite permutation quotient. This yields existence of a good marking for a very general curve.

By isogeny $\End^0(B)=\QQ$, hence $\End(B)=\ZZ$. The minimal class is primitive by its symplectic coordinates and spans the Hodge line. The Abel curve pushes to $N$ times this class since $j\lambda_J^{-1}\widehat j=N\Theta_B^{-1}$. Thus $N\mid s_B\mid d_B\mid N$. Lemma~\ref{mix} gives the power formula. For finitely many levels intersect the resulting very general loci before choosing the separate subgroups.
\end{proof}
\section{A Jacobian with real multiplication}

Fix positive integers $r,l$ and a finite set $S$ of primes containing $2$. The degree $r$ counts the places available above each prime in $S$, and $l$ is the number of quotients to be constructed. For Theorem~\ref{main} one takes $l=1$. We need two features of the same family. At a compact-type fiber we need projections onto the hyperelliptic factors. On a very general fiber we need the smallest endomorphism algebra compatible with the prescribed real multiplication.
\begin{lemma}\label{mon}
For fixed $r,S,l$ as above there is a cyclic totally real field $H$ of degree $r$ split at $S$, with ring of integers $O$, and a smooth central curve $C_0$. For any hyperelliptic $X_0$ of genus $h\ge2$ marked at a Weierstrass point there is a family of Jacobians with self-adjoint $O$-action specializing in compact type to
\[
 J_{C_0}\times J_{X_0}^{(c-1)/2}
\]
for a prime $c$. At each $v\mid p\in S$ the central part has at least $l$ symplectic planes, and the tail projector is a nonzero symmetric integral $p$-adic idempotent on the copy indices. On a very general smooth fiber the Hodge group is the full connected symplectic centralizer of $H$, also after any finite level marking.
\end{lemma}
\begin{proof}
Choose a large prime $c$ outside $S$ splitting completely in $\QQ(\mu_{2r},p^{1/r}:p\in S)$ by Chebotarev. Set $m=(c-1)/r$, let $G_0$ be the order-$m$ subgroup of $\FF_c^\times$, and put $G=\FF_c\rtimes G_0$ in its affine action. Take $H=\QQ(\zeta_c)^{G_0}$. Since $-1\in G_0$ and $p\bmod c$ is an $r$th power for $p\in S$, the reality and splitting assertions follow. Denote translation by one by $\sigma$ and inversion of the additive coordinate by $a$.

On a sphere take successive pairs $(u,u^{-1})$ for $u=\sigma$, a generator of $G_0$, and $a$, adding as many translation pairs as necessary. These permutations generate $G$ and have product one. Riemann existence gives a connected regular $G$-cover $Z_0$, with intermediate degree-$c$ curve $C_0=Z_0/G_0$. Each added pair increases its genus by $c-1$ by Riemann--Hurwitz. Choose $g(C_0)\ge rl$. Reserve one $a$ branch point.

For any smooth such cover write $\pi:Z\to C=Z/G_0$. On rational homology $\pi^*$ identifies the intermediate space with $G_0$-invariants. The integral correspondences $\pi_*\sigma^j\pi^*$ for $j\not\equiv0\pmod c$ act there by the sums of shifts $\sum_{t\in G_0}\sigma^{tj}$. The translation-invariant summand of this space is zero, as full invariants come from the sphere. Hence these operators realize the periods $s_j=\sum_{t\in G_0}\zeta_c^{tj}$ in $H$. Indeed the nontrivial translation characters are permuted within their $G_0$-orbits and the period acts by the corresponding embedding on each orbit. These periods, one per orbit, are an integral basis by taking invariants in the basis $\zeta_c^i$, $1\le i<c$, of $\ZZ[\zeta_c]$. The unital action is faithful and self-adjoint since $-1\in G_0$. Thus each split central summand has rank $2g(C_0)/r$ and is unimodular by orthogonality.

\paragraph{The common Hurwitz family.}
Put $A=\langle a\rangle$. Choose a point of $Z_0$ with stabilizer $A$ above the reserved branch point, conjugating the marking if necessary. Glue the induced family of tails $G\times^A X_0$ to $Z_0$ along the orbit of this point and the marked Weierstrass points. Here $a$ acts on $X_0$ by the hyperelliptic involution. The target is a two-component pointed rational curve with one node. Its exterior component retains the other $k$ branch points, and the second carries $s=2h+1$ remaining branch points of the double cover. Both components are stable. Away from the markings and node the map is a principal $G$-bundle, including on the second component where the inverse image is induced from the unramified part of the double cover.

At every node the stabilizer has order two and acts by $(-1,-1)$ on the two tangent lines. Thus the cover is balanced. There is one orbit of nodes. In local parameters the equivariant smoothing and the map to the coarse target are
\[
    xy=t,\qquad X=x^2,\qquad Y=y^2,\qquad XY=t^2 .
\]
We use the stack of balanced admissible $G$-covers with ordered branch points, as in \cite[Theorems 3.0.2 and 4.3.2 of the arXiv version]{ACV}. For precision, use its full \'etale chart at this cover. The pointed twisted base has the two sets of component parameters, of dimensions $k-2$ and $s-2$, and the node parameter $t$. The finite \'etale torsor lifts uniquely up to unique marked isomorphism across nilpotent thickenings. The stabilizer actions remain faithful. All nodes are balanced, so the correction in \cite[Theorem 3.0.2]{ACV} vanishes. In particular the dimension is $k+s-3$ and smoothing the node is unobstructed. The coarse parameter is $t^2$, which must not be treated as an \'etale parameter at zero.

Take a connected smooth affine \'etale chart through a chosen lift, shrinking so there are no other target nodes and both source and intermediate curves remain of compact type. The special source is a tree of smooth components. For the intermediate quotient by $G_0$, the components above the second target component are indexed by $G_0\backslash G/A$. Write an element as $(u,b):x\mapsto ux+b$. Its double coset is given by $b/u$ modulo sign. For $b\ne0$ the stabilizer in $G_0$ of this tail is trivial, since the conjugate reflection fixes $b$. The corresponding component is $X_0$. For $b=0$ the stabilizer acts by the involution and the component is rational. Each meets $C_0$ once. At the latter node the quotient has equation $XY=t^2$, still a nodal family. Although this quotient total space can be singular, $XY=t^2$ is flat over the parameter and its central node is separating. The rational leaf contributes no degree-zero Picard factor. We keep it, so the quotient map remains defined.

The degree-zero Picard schemes (degree zero on each component) are abelian schemes by compact type, with their canonical polarizations. At the special point the product formula follows directly from normalization along a tree: all gluing scalars can be removed by rescaling on components. Pullback for the intermediate quotient and its polarized dual give the correspondences on the entire chart. Identities between them on the smooth open persist by separatedness.

\paragraph{Which loops occur.}
Fix a nearby smooth fiber using this plumbing. Trivialize the sheets from an exterior base point. Meridians of the new disk have image $a$ after using the chosen lift at its attaching point, since the induced cover there is the double cover on each paired sheet. Their product $a^s=a$ recovers the old meridian. We use the right action on $G_0\backslash G$. For a representative $(u,b)$ the label $i=b/u$ changes under right multiplication by $(v,d)$ to $(i+d)/v$. These are precisely the affine permutations in $G$, and $a$ exchanges $i$ and $-i$. The exterior tuple is unchanged and generates $G$ on its own, since its product supplies the omitted involution. In particular the smoothing is connected.

On smooth ordered targets the Hurwitz map is a finite covering locally: the generating tuples of product one form a finite set, and transport over the punctured sphere extends by the cyclic models. A $G$-equivariant automorphism over a fixed target lies in the center, which is trivial since it must commute with translations and with $a$. Ordering at least three points removes target automorphisms.

The smooth-cover locus in the chart maps \'etale to the connected smooth Hurwitz component through the plumbing. Its image is open and dense since the component is smooth and connected. Shrinking both spaces gives a finite \'etale surjection over a dense open. The fundamental group of that open surjects onto that of the component by perturbing loops off the complement. Hence the image of the chart group has finite index, transporting base points along paths in the chart. This persists under finite level marking. A single smoothing disk would not justify this step.

Let $P$ be a braid path to another tuple. A full twist $T$ on a consecutive block conjugates that block by its product and fixes the other entries. If this product is one, the tuple returns exactly. Thus $PTP^{-1}$ (paths in travel order) is pure and returns to the original based tuple, even if $P$ changes it. One can work over unordered configurations during the path. The composite lifts to ordered configurations and then to the Hurwitz component. A positive power lies in the chart subgroup by its action on cosets. This applies to the transported four-point twists in Appendix~\ref{matrixproof}. For the transported twist across the two pairs in the detection argument we use a kernel word, so the two reflections at that crossing coincide. Only returning loops are raised to powers.

On a plumbed complex fiber the homology is the orthogonal sum
\[
    U\oplus(V\otimes W^-),\qquad
    U=H_1(C_0,\QQ),\quad V=H_1(X_0,\QQ),\quad
    W^-=\{z\in\QQ^{\FF_c}:az=-z\}.
\]
The vectors $w_i=(\delta_i-\delta_{-i})/2$, with one $i$
from each nonzero pair, index the copies of $V$ and are made
orthonormal by using twice the dot product. Write
$P^-=(1-a)/2$, so $w_i=P^-\delta_i$ also gives the signed
convention $w_{-i}=-w_i$, $w_0=0$. For the integral comparison use $w_i$ as the label of one whole copy, with $w_{-i}=-w_i$. In the regular cover a tail has label $(u,b)$ modulo $(u,b)\sim(-u,b)$. Changing the representative changes the parameterization by the hyperelliptic involution. The row of pullback on that tail reads the copy $b/u$ with the corresponding sign, and reads zero at $b=0$. Let $R$ denote this signed matrix. The dual is $R^t$ for the product polarizations, and $R^tR=mI$ since each nonzero pair has $m$ lifts. On the special fiber $\sigma^j$ carries $(u,b)$ to $(u,b+j)$ without changing the tail parameterization. Thus pullback followed by translation and pushforward gives
\[
    R^t\sigma^j R:w_i\longmapsto
        \sum_{u\in G_0} w_{i+j/u}
           =\sum_{t\in G_0}w_{i+tj}.
\]
Indeed the lifts of the chosen sign are represented once each by $(u,ui)$, $u\in G_0$. This computes the integral operator, without dividing by the degree $m$. On the smoothed fiber the same formula holds by compact-type specialization: collapsing the separating necks identifies first homology with the direct sum on components, preserving all pairings, and pullback and its dual specialize as maps of abelian schemes. The translate sums commute with inversion and are symmetric. By the Fourier decomposition below the $v$-projector has rank $m/2$ on copy indices. Indeed each idempotent of $O\otimes\ZZ_p=\prod_{v\mid p}\ZZ_p$ is a $\ZZ_p$-linear combination of the integral periods. Symmetry makes the image an orthogonal direct summand, so its reduction retains the same rank. In particular the rational expression for $P^-$ introduces no denominator into the dyadic lattice.

\paragraph{Twists from the branch points.}
Write $N_v(x)=\langle x,v\rangle v$. For a contour with trivial sheet permutation the preimage of an annular neighborhood is a disjoint union of annuli mapping with degree one. The base twist lifts to their product of twists. To fix the lift, take it to be the identity off the lifted annuli and use the degree-one identifications on them. On the regular cover this construction commutes with the deck group, so the induced lift on the intermediate curve computes transport with the given sheet marking. Its logarithm is the sum of the corresponding $N_v$ by the intersection formula for a Dehn twist, since the curves are disjoint. With finite markings we divide the logarithm of a positive power by that power in the rational Lie algebra.
On the base sphere the original point with permutation $a$
is now a disk with $2h+1$ successive branch points having
that same permutation. Every contour enclosing just two
consecutive ones has trivial monodromy. The twist lifts to
simultaneous twists about its preimages and gives a loop
on the Hurwitz component after a positive power.
All twists below may be replaced by positive powers, also
after finite markings. On each paired sheet the two boundary
lifts of the little disk are opposite classes, the vanishing
cycle of the joining arc with its two signs. The fixed sheet
contributes zero. Thus the logarithms give nonzero multiples
of $N_v\otimes1$, with $v$ running through the consecutive
vanishing cycles. These $2h$ vectors are a basis of $V$:
adjacent arcs meet once upstairs, disjoint arcs have zero
intersection, and the resulting alternating chain matrix has
determinant one. They generate $\mathfrak{sp}(V)$ under the
symmetric-square description. Indeed the bracket of the
squares for adjacent vectors yields their symmetric product,
and bracketing along the chain successively yields every
symmetric product.

Choose two disjoint such two-point disks giving independent
orthogonal vectors $v,w$. Join them by an embedded strip with
prescribed sheet transport $\gamma\in G$. This is possible
by filling the first disk temporarily, dragging it round a
based loop in the complement of the other disk and remaining
branch points, and transporting an initial strip by the
isotopy. Both disks have total monodromy one and the remaining
branch permutations generate $G$ since at least one copy
of $a$ remains. For precision, in the temporarily filled base a strip centerline, extended to the center of the first disk, changes up to homotopy by inverse concatenation with the track. This follows by taking the boundary of the isotopy square. Its transport in the filled base agrees with that in the original exterior because a meridian of the whole disk acts trivially. Disks may be pushed along self-intersecting tracks by isotopy extension, returning the parametrization at the end. The endpoint image of the initial strip is embedded, irrespective of the track. Only the final contour is lifted here. No lift of this push fixing every sheet is needed.
The outside boundary of the joined disks has
trivial monodromy. In the lift along letter $i$ its class is
\[
                    v\otimes w_i+w\otimes w_{\gamma i}
\]
with consistent boundary orientations, since the two traversals
of the strip cancel. Indeed each contour returns to the sheet on which its traversal starts, so the return passage lifts to the very same strip as the outward passage. Subtract the logarithms of the individual
contours from the new logarithm. The resulting mixed tensor
between $v$ and $w$ has matrix proportional to
$P^-\gamma P^-$ on $W^-$, by summing over $i$. In the twice-dot-product metric, $\sum_i w_{\gamma i}\langle w_i,-\rangle=2P^-\gamma P^-$ on this subspace. The transpose appears in the opposite block. Although the entire tensor is symmetric, the block from one independent vector to the other need not be symmetric.
Over an algebraic closure these matrices span
$\bigoplus_\tau\operatorname{End}(W^-_\tau)$ for the embeddings
of $H$, by compressing the Fourier matrix units described
below. Each block is nonzero, of
dimension $m/2$, since inversion pairs opposite characters
in each orbit.

Conjugation by the simultaneous $\operatorname{Sp}(V)$
carries $v,w$ to any independent orthogonal pair. Indeed
the connected group with this Lie algebra acts on the
monodromy Lie algebra by conjugation. Split $V$ into two
nonzero orthogonal symplectic summands. Taking these vectors
one in each summand gives all off-diagonal symplectic blocks
at each $\tau$, independently. Their brackets
give the full symplectic
Lie algebra on each $V\otimes W^-_\tau$.

\paragraph{Central coupling by a relative chain calculation.}
Write $D$ for the first two-point disk, containing $P,P'$, and $Q$ for the next branch point. Let $v$ be the vanishing class of $PP'$ and $w$ that of $PQ$, oriented so that $\langle v,w\rangle=1$. In this paragraph we only push $D$ along tracks whose transport on the entire regular cover is trivial. This restriction is unnecessary in the preceding strip argument.

Fill $D$ temporarily by an unbranched disk downstairs. Upstairs this replaces the inverse image by $c$ disks $D_i$, since the boundary permutation is the identity. Call the filled cover $\overline C$. It retains the central part and the tails of genus $h-1$. To recover the original surface remove these disks and glue an annulus between the circles for $i$ and $-i$ for each nonzero pair, and a disk for the fixed letter. The oriented boundary classes $d_i=v\otimes w_i$ satisfy $d_{-i}=-d_i$, $d_0=0$. Capping the tails projects the homology of either surface onto $U$. More explicitly, keep the preimage of the exterior of the large tail disk and cap its boundary circles. The boundary permutation of the large disk is still $a$, so this capped surface is $C_0$. Each tail piece meets the exterior along a single circle. Consequently projection to the capped exterior kills chains closed in the tail, including all the new boundary circles.

Choose a based loop in the punctured central sphere outside the large disk whose lift in $Z_0$ closes, and connect its base point to the center of $D$ by a fixed path in the tail region. The resulting track $\gamma$ in the filled base has trivial transport. Push the parametrized disk around it by an isotopy fixing the remaining branch points and returning the disk pointwise, using a framing along the track. The isotopy lifts to $\overline C$ starting at the identity: away from small fixed branch neighborhoods this is covering homotopy lifting, and on the neighborhoods it is constant. At the endpoint each $D_i$ is fixed pointwise since its center returns to the same sheet. Extend this endpoint by the identity on the removed annuli and the fixed disk. Denote the resulting diffeomorphism of the original surface by $F$. We only require $F$ to transport a contour. The twists about that transported contour supply the group elements.

Before pushing, a lift of the contour around $P,Q$ has class $w\otimes w_i$ up to a common orientation. On a moving pair its representative crosses the annulus once and returns outside it, switching sheets at $Q$. In the filled surface the outside segment extended by radii is thus a path $\delta_i$ between the centers of $D_i,D_{-i}$. Orient it from $i$ to $-i$. To see the endpoints directly, the part of the contour cutting off $P$ inside $D$ has transport $a$ on closing along the boundary, and so does the outside part cutting off $Q$. Let $z_i$ denote the transported lift class. The annulus segment cancels when we subtract the original contour, and the radii are unchanged at the endpoint. The difference is therefore represented on the filled side by $F_1\delta_i-\delta_i$, up to boundary circles, where $F_t$ is the lifted isotopy on $\overline C$. The boundary of the swept square gives
\[
 [F_1\delta_i-\delta_i]=[\gamma_{-i}]-[\gamma_i]
 \quad\text{in }H_1(\overline C,\QQ).
\]
Here $\gamma_j$ is the track of the $j$th center. The two relative paths themselves are not asserted to be cycles. Capping removes the connectors and the original contour projects to zero. Hence $\operatorname{pr}_U z_i$ is the difference of the two projected central lifts, up to orientation. This argument also accounts for windings around the temporarily filled disks.

The transported contour has trivial permutation and $F$ fixes the $d_j$. Thus $z_0=0$, $z_{-i}=-z_i$, and $\langle d_j,z_i\rangle$ is zero off the pair of $j$ and is $\pm1$ with opposite signs on it. Its twist logarithm, normalized for the chosen finite marking, is $N=\sum_i N_{z_i}$. In particular
\[
 \operatorname{pr}_U N(d_j)=\pm2\operatorname{pr}_U z_j
 \qquad(j\ne0).
\]
The two sheets add because both the class and its intersection change sign. This argument is over $\QQ$ and imposes no division on the integral tail lattice.

\paragraph{Spanning the central space.}

These differences span $U$. Indeed identify the sheets with
right cosets $G_0\backslash G$, taking the pair of translations
$\sigma,\sigma^{-1}$, where $\sigma:x\mapsto x+1$. The two
projected lifts of a loop based on the identity sheet of
$Z_0$ are obtained by applying $\pi_{0,*}\sigma$ and
$\pi_{0,*}\sigma a$, where $\pi_0:Z_0\to C_0$, since
$\sigma a=a\sigma^{-1}$. All central homology classes upstairs
are spanned by such loops avoiding the marked points.
The adjoint product $TT^\dagger$ of $T=\pi_{0,*}\sigma(1-a)$ is
$2\pi_{0,*}(1-\sigma^2a)\pi_0^*=2(m-s_2)$ on $U$, by the period calculation above
and the genus-zero base. Indeed $(1-a)^2=2(1-a)$ and $\sigma a\sigma^{-1}=\sigma^2a$. Each conjugate of $s_2$ is a sum of $m$ nontrivial roots of unity and has real part strictly smaller than $m$. Thus $TT^\dagger$ is invertible. The lifts used here span all of $H_1(Z_0,\QQ)$ before applying $T$: deletion of the ramification points and their full fibers surjects on first homology, and a punctured disk around the reserved branch retracts to its boundary. This proves the required spanning assertion with closed regular lifts alone.

There is also a direct check that no central summand escapes detection. If $\xi\in H^1(C_0,\QQ)$ annihilates these differences, then $y=\pi_0^*\xi$ is fixed by $G_0$ and $(1-a)^*\sigma^*y=0$. Thus $y$ is fixed by $\sigma a\sigma^{-1}$ as well as $a$, hence by $\sigma^2$. Since $c$ is odd, this gives all translations. But $H^1(Z_0,\QQ)^G=H^1(\mathbb P^1,\QQ)=0$ by averaging, and $\pi_0^*$ is injective. This check does not require a period eigenvalue calculation.
\paragraph{Separating the embedding spaces.}
Here are details of the linear algebra used in both steps. In the complex permutation module Fourier inversion in translations supplies every character projector. Multiplication by $G_0$ connects any two characters in one orbit, giving independent matrix units within each orbit. Compressing by $P^-$ therefore gives the full endomorphisms on its image in each orbit. For orthogonal symplectic spaces $A,B$ the mixed tensors $x\odot y$ in $\mathrm{Sym}^2(A\oplus B)$ bracket in pairs to yield
\[
 \langle x,x'\rangle y\odot y'+\langle y,y'\rangle x\odot x'
 \quad(x,x'\in A,\ y,y'\in B)
\]
up to a global sign. Taking $x=x'$ or $y=y'$ gives all squares on each side. This proves the tail assertion. To isolate the mixed central and tail parts of the transported twists, conjugate by minus the identity on the chosen tail embedding and subtract. This element lies in the connected symplectic group already obtained on that tail. There are no cross-embedding terms since monodromy commutes with $H$. Under the full tail group the mixed submodule generated by these tensors is the tail tensored with the span of their contractions on the central side: the standard representation is absolutely irreducible and its group algebra contains all matrix units. More explicitly, projection of $N(d_j)$ to the central space at $\tau$ is obtained already from the $\tau$-component of $d_j$ because $N$ commutes with $H$. The sign conjugation isolates this mixed block alone. The spanning calculation therefore gives the whole mixed space separately at each embedding, ruling out a diagonal identification of two factors. The same bracket now supplies all central blocks.

Thus connected monodromy is the product of the symplectic groups of the embedding spaces after scalar extension. Finite markings preserve the Lie algebra. On the connected smooth quasi-projective base of smooth fibers the family supplies an integral polarized variation. Its very general Hodge group contains connected monodromy by \cite{A} and centralizes the self-adjoint action inside the symplectic group. This proves equality.
\end{proof}

\begin{corollary}\label{endo}
A very general $J$ in Lemma~\ref{mon} is simple with endomorphism ring $O$. On products of varieties isogenous to it all rational Hodge classes are generated by divisors.
\end{corollary}
\begin{proof}
The commutant is scalar on each embedding space, hence $H$ over $\QQ$ by dimension. Integral endomorphisms form an order containing $O$. A field has no nontrivial idempotent, giving simplicity up to isogeny by complete reducibility. On tensor powers the first fundamental theorem for symplectic groups \cite{W} generates invariants by pairings separately in each embedding. Passing to exterior powers in characteristic zero and descending the spanning assertion by base change expresses all invariants as products of degree-two invariants. The latter are divisor classes by the Lefschetz $(1,1)$ theorem. Rational Hodge structures are unchanged by isogeny.
\end{proof}

\section{Simultaneous realization and integral lattices}\label{sec:positions}
We first describe the data that can be prescribed. At a place $v$ above $p$, a diagonal entry $a_i$ specifies a cyclic factor of order $p^{a_i}$ on $Y_i$. An off-diagonal entry $b_{ij}$ specifies the corresponding mixed factor on $Y_i\times Y_j$. When $l=1$ only the diagonal remains and the inequalities below are automatic.

Fix $l,r\ge1$ and a finite set $S$ of primes containing $2$. For each $p\in S$ take $r$ symmetric arrays of nonnegative integers $(b_{ij,v})_{1\le i,j\le l}$. The indices $v$ will be the primes above $p$ in a totally real field $H$ split at $S$. Put $a_i=b_{ii}$ locally and require
\begin{equation}\label{eq:triangle315}
 b_{ij}\le\min(a_i,a_j),\qquad b_{ij}+b_{jk}\le a_j+b_{ik}.
\end{equation}
Write $M_{ij}=\bigoplus_{p\in S,v\mid p}\ZZ/p^{b_{ij,v}}\ZZ$ and $I_i=\prod_{p\in S,v\mid p}v^{a_{i,v}}$.
For two isogenous principally polarized varieties with common endomorphism ring $O=\mathcal O_H$ define $d_{ij,v}$ as the valuation of the ideal generated by $f^\dagger f$ for $f:Y_j\to Y_i$.
\begin{theorem}\label{array}
For fixed $r,l,S$ and finite bounds $a_{i,v}\le A_p$, there is a single simple Jacobian $J=Y_0$ with endomorphism ring $O$, $[H:\QQ]=r$, admitting for each such array principally polarized quotients $Y_i$ with the same endomorphism ring, such that
\[
 \D(Y_i)\simeq\mathcal B_{ii}\simeq M_{ii},\qquad
 \mathcal B_{ij}\simeq M_{ij},\qquad
 d_{0i,v}=a_{i,v},\quad d_{ij,v}=a_{i,v}+a_{j,v}-2b_{ij,v}\quad(v\mid p\in S).
\]
All mixed groups involving $J$ vanish. Rational Hodge classes on all products are generated by divisors. All distances outside $S$ can be made zero precisely when each $[I_i]$ is a square in the narrow class group of $O$. This holds automatically for the fields used here when $r$ is a power of two.
The inequalities \eqref{eq:triangle315} are necessary for equality in the Jacobian bound \eqref{eq:abellimit317} below, with $b_{ij,v}$ the local lengths of the mixed groups.
\end{theorem}

\subsection{Realizing the prescribed denominators}
In this section $K=\CC$.
\begin{lemma}\label{lem:planes315}
Assume \eqref{eq:triangle315}. Let $\Lambda$ be unimodular symplectic over $\ZZ_p$ of rank at
least $2l$. There are lattices
$\Lambda\subseteq\Lambda_i\subseteq p^{-a_i}\Lambda$ with
$\Lambda_i^\#=p^{a_i}\Lambda_i$, where the dual is for the
original form, such that
\[
            \max\{t\in\ZZ:p^{-t}\Lambda_j^\#
                         \subseteq\Lambda_i\}=b_{ij}.
\]
Conversely the three-index inequality of \eqref{eq:triangle315}
is necessary for any such maxima.
\end{lemma}
\begin{proof}
In symplectic plane $k$ with basis $e_k,f_k$ use generators
\[
          p^{-b_{ik}}e_k,\qquad p^{-(a_i-b_{ik})}f_k
\]
for $\Lambda_i$, repeating the first plane's exponents on any
unused planes. This gives the stated duality. On plane $k$ the
maximum is
$\min(b_{ik}+a_j-b_{jk},b_{jk}+a_i-b_{ik})$.
Each term is at least $b_{ij}$ by \eqref{eq:triangle315},
and equality in the minimum holds at $k=i$. Conversely compose
$p^{a_k-b_{jk}}\Lambda_k\subseteq\Lambda_j$ and
$p^{a_j-b_{ij}}\Lambda_j\subseteq\Lambda_i$ to obtain the
required inequality.
\end{proof}
\subsection{Restrictions imposed by the polarizations}

Let $(Y_i,\Theta_i)$ be mutually isogenous principally polarized
abelian varieties over $K$ with common endomorphism ring the
full ring of integers $O$ of a totally real field $H$. We
identify these rings by conjugation through the isogenies
over $K$. This is independent of the chosen isogeny since
$H$ is commutative. The Rosati involutions are trivial on
$H$, by positivity. Thus the adjoint
$f^\dagger=\Theta_j^{-1}\widehat f\Theta_i$ of
$f:Y_j\to Y_i$ is $O$-linear, and we can form the ideal
\[
   \mathfrak D_{ij}=
   \big( f^\dagger f : f\in\Hom_K(Y_j,Y_i)\big)\subseteq O,
   \qquad d_{ij,v}=v(\mathfrak D_{ij}).
\]
Here and below $v$ denotes a finite prime of $O$ with
valuation normalized by a uniformizer. A single local generator
of the rank-one module $\Hom_K(Y_j,Y_i)\otimes_O O_v$
computes $d_{ij,v}$, as any change of generator multiplies
its adjoint product by a unit square. Write $b_{ij,v}$ for
the $O_v$-length of $\mathcal B_{ij}\otimes_O O_v$ and
$a_{i,v}=b_{ii,v}$. In these definitions we identify
$\widehat Y_j$ with $Y_j$ by the polarization, so
$\mathcal B_{ij}$ is the quotient of the Hom module by
the maps factoring through pointed Jacobians.
In particular this is a cyclic module locally, even when
the underlying abelian group is not cyclic. Its length is finite: a smooth complete-intersection curve in $Y_j$ cut out by general members of a sufficiently high multiple of its principal polarization has class a positive multiple of the minimal class. Its Jacobian thus gives a nonzero scalar by Lemma~\ref{mix}. Postcomposition shows that this scalar annihilates the quotient. In dimension one use $Y_j$ itself.

\begin{proposition}\label{prop:distance317}
At each $v$, suppressing $v$ in the notation, the $d_{ij}$
form an integer pseudometric with even triangle perimeters,
and
\begin{equation}\label{eq:limits317}
 \begin{split}
 b_{ij}&\le\min(a_i,a_j),\\
 b_{ij}&\le b_{ik}+(d_{ik}+d_{kj}-d_{ij})/2.
 \end{split}
\end{equation}
If $Y_0=J$ is a pointed curve's Jacobian with its canonical
polarization, then
\begin{equation}\label{eq:abellimit317}
     b_{ij}\le (d_{0i}+d_{0j}-d_{ij})/2
                         \qquad (i,j\ne0).
\end{equation}
Moreover every $\mathfrak D_{ij}$ has square class in the
narrow ideal class group, meaning that its class belongs to
$\operatorname{Cl}^+(O)^2$.
\end{proposition}

\begin{proof}
Fix $v$. The adjoint interchanges the two Hom modules, and
$f^\dagger f=ff^\dagger$ under our ring identifications.
Thus $d_{ij}=d_{ji}$ and clearly $d_{ii}=0$. Composing
primitive generators from $j$ to $k$ and $k$ to $i$ gives a
multiple of the primitive generator from $j$ to $i$, with
coefficient of valuation
\[
                    (d_{ik}+d_{kj}-d_{ij})/2.
\]
Indeed adjoint products multiply and rescaling contributes a square. Thus this valuation $c_{ikj}$ is a nonnegative integer, proving the triangle and parity assertions. To see the length bounds, write $u_{ij}$ for a local generator and $\varpi$ for a uniformizer. The factorization submodule is $\varpi^{b_{ij}} O_v u_{ij}$. Composition is $O$-bilinear and preserves factorizations on either side, so it localizes even when $u_{ij}$ is not global. Compose with the diagonal submodules at the two ends to get $b_{ij}\le\min(a_i,a_j)$. The product $(\varpi^{b_{ik}}u_{ik})u_{kj}$ gives $b_{ij}\le b_{ik}+c_{ikj}$. For $k=0$ the product $u_{i0}u_{0j}$ already factors through the Jacobian after localization, proving \eqref{eq:abellimit317}.

For any nonzero rational homomorphism $f:Y_j\to Y_i$ the
integral Hom module is $\mathfrak a f$ for a fractional ideal
$\mathfrak a$ of $O$. Hence $\mathfrak D_{ij}=(f^\dagger f)
\mathfrak a^2$, since the ideal generated by squares of elements of $\mathfrak a$ has twice its valuation at every place. This uses ideal generation, not additive generation by squares.
The multiplier $f^\dagger f$ is totally positive since
$f$ is a quasi-isogeny and the two polarizations are positive.
Equivalently one can evaluate their Riemann forms on each
real eigenspace. This proves the class assertion.
\end{proof}
\section{Proof of the realization theorems}

\label{sec:assembly}
We prove Theorem~\ref{array} first. The local calculation at $v\mid p\in S$ is the heart of the argument. In a common coordinate $x\in H$, the Hodge lattice will allow $v(x)\ge-b_{ij,v}$, whereas algebraic classes will give exactly $v(x)\ge0$ after completion. The quotient of these two lattices supplies the required cyclic factor. We treat the auxiliary primes separately.
\begin{proof}[Proof of Theorem~\ref{array}]\leavevmode\par
\emph{Preparing the family.}
Use Lemma~\ref{mon} and choose $h\ge2$ large enough for Theorem~\ref{thm:hyp317} at all levels $D_p=p^{A_p}>1$. Choose a single marked hyperelliptic tail with Jacobian $J_0$ and quotients
\[
 u_p:J_0\to B_p,\qquad u_p^*\Theta_{B_p}=D_p\lambda_0,
 \qquad \End(B_p)=\ZZ,\qquad s_{B_p}=D_p .
\]
For $0\le t\le A_p$ put $H_{p,t}=p^{A_p-t}\ker u_p$, with $H_{p,0}=0$ also when $A_p=0$. In an adapted symplectic basis the top kernel is a free coordinate half. Division by $p^t$ on that half gives $H_{p,t}$, Lagrangian at its level. Inclusion into level $p^{t+1}$ multiplies numerators by $p$. Write $\lambda$ for the family polarization and $g$ for the dimension.

\emph{Multipliers.}
Make the following choices for the finite list of all arrays at once. For each array and label take a prime $\mathfrak q_i$ in the narrow class $[I_i]^{-1}$, so $(\eta_i)=I_i\mathfrak q_i$ with $\eta_i$ totally positive. Chebotarev in the narrow Hilbert class field gives a positive-density set of primes of $H$ in that class \cite{N}. Those of residue degree greater than one have density zero, as their norms are at least the squares of the underlying rational primes. Exclude ramification, $S$, primes at most $g$, and all rational primes already used. Since $H/\QQ$ is Galois the chosen degree-one primes lie over completely split $q_i$. The same finite avoidance applies to the square-class option below.

\emph{Quotient lattices.}
Write $j_i:J\to Y_i$ for the quotient to be defined. Identify rational homologies through $j_i$, with source lattice $\Lambda$. At the compact-type point, for each $v\mid p\in S$, use Lemma~\ref{lem:planes315} on the central part. In plane $k$ the numerator subgroup at level $p^{a_i}$ has generators $p^{a_i-b_{ik}}e_k,p^{b_{ik}}f_k$. Pairing with both shows it equals its annihilator, without a freeness assumption.

On the $t_0=(c-1)/2$ tails put $K_t=H_{p,t}^{\,t_0}$ and use $E_v K_{a_{i,v}}$ on summand $v$. The integral symmetric idempotent acts on copy indices and preserves every $K_t$. For $x$ in its image, $\langle x,E_v y\rangle=\langle x,y\rangle$. Thus the annihilator in that summand is $K_t\cap\operatorname{im}E_v=E_v K_t$, including at two. In particular the entire tail subgroup for any label lies in $K_{A_p}$. At $\mathfrak q_i$ take a Lagrangian modulo $q_i$ on that summand for label $i$ only. Elsewhere keep the original lattice. All subgroups are $O$-stable since at split places $O_v=\ZZ_p$.

On every component the enlarged lattice $\Lambda_i$ has dual $\Lambda_i^\#=\eta_i\Lambda_i$ for the original form, since the multiplier is locally a unit times the chosen level. Thus the form $\lambda\eta_i$ is unimodular on the new lattice and positive by total positivity. Indeed if $\Lambda'$ corresponds to a subgroup of the level-$p^a$ module with numerator submodule $K$, then $p^{-a}(\Lambda')^\#/\Lambda=K^\perp$ under the level identification. Hence $K^\perp=K$ implies $(\Lambda')^\#=p^a\Lambda'$. The scaled Riemann form remains alternating over the integers, including at two. No choice of a quadratic refinement is needed for a polarization homomorphism. This constructs a principal polarization $\Theta_i$ on the quotient $j_i:J\to Y_i$, with $j_i^\dagger j_i=\eta_i$. Put $j_0=1$, $\eta_0=1$.

Take a common multiple of the exponents of all kernels for both options when available. The full marking at this level is finite \'etale. A connected component through one basis at the distinguished fiber surjects onto the connected base. All subgroups are recorded in this one basis, with no requirement that they be coordinate subgroups. The subgroup identities and dualities persist by parallel transport. The splitting into a central factor and tails is used only at the distinguished fiber. In particular we do not extend those projections to the generic fiber.  

\emph{Descent of the polarizations.}
To verify descent on the whole marked base let $Q_i=\widehat j_i^{-1}\lambda\eta_i j_i^{-1}$ in the rational Hom group from the quotient to its dual. Choose $b>0$ with $bQ_i$ a morphism. The integral lattice computation holds on every fiber by parallel transport. Thus $bQ_i$ kills the full $b$-torsion fiberwise and therefore on the finite \'etale subgroup scheme. It factors through multiplication by $b$, giving $Q_i$ integrally on the family. Total positivity on the real eigenspaces and unimodularity show it is a principal polarization on each fiber. The pullback of the Poincar\'e bundle along the graph of a polarization gives a relatively ample bundle representing twice its class. Thus the projectivity required for Lemma~\ref{sp} does not require a global theta divisor. Each principal class admits a symmetric representative over $\CC$ by translation. 

\emph{Compatibility of the identifications.}
At the compact-type point the orbit sums preserve the center and permute or combine the tail copies. Their $O$-action descends through the stable subgroups. At a very general smooth point Corollary~\ref{endo} gives rational endomorphism algebra $H$ on $J$ and hence, by conjugation, on each quotient. Maximality gives integral ring $O$. No such endomorphism restriction is imposed at the special point. The polarized integral variation on the marked smooth base satisfies \cite{A}. For all products, after Tate twists and clearing denominators of rational Hodge tensors, \cite{CDK} gives countably many proper exceptional loci. Integral algebraic classes are treated separately below.

\emph{The integral Hodge lattice.}
Parametrize mixed tensors from $\widehat Y_j$ to $Y_i$ by
\[
 T_{ij}(x)=j_i x\lambda^{-1}\widehat j_j,\qquad x\in H.
\]
Under $\Theta_j$ this is $j_i x\eta_j j_j^{-1}$. Its adjoint product is $\eta_i\eta_j x^2$. For an individual entry use $i=j$, since every endomorphism in $H$ is self-adjoint. The integrality criterion in these coordinates is
\[
                      x\Lambda_j^\#\subseteq\Lambda_i.
\]
Indeed $\lambda$ identifies the dual lattice with $\Lambda_j^\#$. At $v\mid p\in S$ the central planes impose $v(x)\ge-b_{ij,v}$ with equality allowed. On the tail, for $a_i\le a_j$, multiplication by $p^{a_j-a_i}$ carries the enlarged $j$-lattice into the $i$-lattice by the coordinate description of $H_{p,t}$. Thus denominator $p^{a_i}$ is allowed. Duality handles the reverse order. For $J$ against label $i$, plane $i$ has an unenlarged direction, forcing $b_{0i}=0$. On a single factor self-adjointness gives an alternating tensor integrally by Lemma~\ref{mix}. Local integrality suffices globally by the lattice criterion for complex tori. The local conditions describe the completion of the global Hom lattice: they give a fractional ideal of $O$ since only finitely many valuations are constrained differently from $v(x)\ge0$. A local generator has $v(x)=-b_{ij,v}$, so the adjoint formula gives $d_{ij,v}=a_{i,v}+a_{j,v}-2b_{ij,v}$.

\emph{Algebraic lower bound.}
The Abel curve on $J$ supplies all $x\in O$ in every mixed position by applying $j_i x$ and $j_j$ on the two sides. For an individual position $j_i z$ gives $z^2$. The additive span of squares is all of $O$: it contains $2O$ by taking differences of squares of $z+1,z,1$, and squaring is surjective modulo two since two splits completely. Thus this argument loses no factor of two.

\emph{Excluding extra cycles.}
For every array, pair and $x\in H$, the tensor $T_{ij}(x)$ is a flat rational section over the entire connected marked base. If integral at one point it is integral everywhere. Exclude the countably many exceptional sets of Lemma~\ref{sp} for these integral mixed sections before choosing the very general smooth point. Thus any algebraic entry there is algebraic at the compact-type point with exactly the same $x$. For an individual cycle first take the mixed component of its diagonal.

Fix $p\in S$ with $D_p>1$. Write $P$ for projection to all tails at that point and $u=u_p^{\times t_0}$. Choose an integer $n$ prime to $p$ killing the prime-to-$p$ parts of both quotient kernels. Then $\psi=nuP$ kills both kernels: their central parts disappear under $P$ and their $p$-primary tail images lie in $K_{A_p}=\ker u$. Hence $\psi=f_i j_i=f_j j_j$ for actual homomorphisms to $B_p^{t_0}$.

Let $X(x)$ be the tail matrix of $x$. In $\QQ_p$ it is $\sum_{w\mid p} x_w E_w$ by the action on copy indices. Push the two factors of the specialized mixed class by $f_i,f_j$. In principal coordinates the result is
\[
 f_i T_{ij}(x)\widehat f_j
 =\psi x\lambda^{-1}\widehat\psi
 = n^2 D_p X(x)(\Theta_{B_p}^{\times t_0})^{-1},
\]
since $u_p\lambda_0^{-1}\widehat u_p=D_p\Theta_{B_p}^{-1}$. Here the matrix multiplies the inverse product polarization on the left. Each entry between the two target products is algebraic by projection to that pair and subtraction of the two axis classes. In particular we have used no $p$-adic projector as a morphism of varieties. The scalar in each entry therefore belongs to $D_p\ZZ$ by Lemma~\ref{mix}, $\End(B_p)=\ZZ$ and $s_{B_p}=D_p$. Cancel $D_p$ in $\QQ_p$ and use that $n$ is a unit. This proves $X(x)\in M_{t_0}(\ZZ_p)$.

Only now multiply by $E_v$. The matrix $X(x)E_v=x_vE_v$ is integral, and $E_v$ has a unit entry since a nonzero idempotent cannot be divisible by $p$. Thus $x_v\in O_v$. It is important to retain all matrix entries. For example, the symmetric idempotent $I_3-\mathbf{1}\mathbf{1}^t/3$ for $\mathbf{1}=(1,1,1)^t$ is integral at two and has no unit on the diagonal. When $D_p=1$ the Hodge lattice itself forces $x_v\in O_v$.

Let $Z$ denote the additive subgroup of algebraic coordinates in this position. We have proved
\[
 O\otimes\ZZ_p\ \subseteq\ Z\otimes\ZZ_p\
 \subseteq\prod_{v\mid p}O_v=O\otimes\ZZ_p.
\]
The first inclusion comes from the Abel curves. For the second, every global generator satisfies the valuation test and $Z$ is finitely generated as a subgroup of the integral Hodge lattice. This excludes congruences between places even for an individual entry, without assuming $O$-stability of $Z$. The quotient at $v$ is $p^{-b_{ij,v}}\ZZ_p/\ZZ_p$.

\emph{Other primes.}
At $\mathfrak q_i$ a mixed pair with another label admits no denominator since a Lagrangian does not contain the whole torsion summand. For two copies of label $i$ or its individual term the allowed lattice there is $\eta_i^{-1}O_{\mathfrak q_i}$. The curve class $\Theta_i^{g-1}$ gives $x=(g-1)!/\eta_i$, a local generator since $q_i>g$. The diagonal supplies the mixed version. At $\mathfrak q_i$ the local distance to $J$ is one in this construction. Other places have the original lattice. This completes the calculation with auxiliary primes. No stability under $O$ of the individual cycle image has been assumed. At each rational prime the lower and upper bounds agree on the full local lattice: at an auxiliary prime $O$ is already represented, and the one extra cyclic quotient is generated by the factorial class.

\emph{Vanishing of auxiliary distances.}
Proposition~\ref{prop:distance317} for $(0,i)$ gives necessity. Conversely choose a degree-one prime $\mathfrak a_i$ in a class $C_i$ with $C_i^2=[I_i]^{-1}$, using distinct rational primes as above. Take $I_i\mathfrak a_i^2=(\eta_i)$ with totally positive generator. Use $J[\mathfrak a_i]$ there. Off $S$ the lattice is $\mathfrak a_i^{-1}\Lambda$, self-dual for the scaled form. Allowed coordinates are locally $\mathfrak a_i^{-1}\mathfrak a_j^{-1}$, with $\mathfrak a_0=O$. Products of elements $z_i,z_j$ of these respective inverse ideals occur via $j_i z_i,j_j z_j$ on the Abel curve. These maps are integral by the lattice inclusions. For an individual entry choose $z_i$ of minimum local valuation. Its square generates the extra cyclic quotient of order $q_i^2$ since the place has degree one. Indeed $v(\eta_i)=2v(\mathfrak a_i)$ there and $v(x)=-v(\mathfrak a_i)-v(\mathfrak a_j)$ for a local generator, so the adjoint formula gives distance zero. This option leaves the calculation at $S$ unchanged.

Finally suppose $r$ is a power of two. If the narrow
class number were even, the maximal elementary abelian
two-extension of $H$ unramified at all finite primes would
be nontrivial by class field theory \cite{N}.
It is Galois over $\QQ$ by its characterization, and its
group over $\QQ$ is a finite two-group since $H/\QQ$ is
cyclic of degree $r$. The only possible finite ramification
is at $c$, with inertia of order $r$ there. This is a
proper subgroup, contained in a normal subgroup of index
two. Its fixed quadratic field would be unramified at
all finite primes, impossible by the discriminant formula
for quadratic fields. Thus the narrow class group has odd
order, and every class is a square.

\emph{Necessity and products.}
Taking primary parts of the finite lattice quotients and using complete splitting identifies their underlying groups with $M_{ij}$. The same calculation with one label zero gives a zero mixed group. The computed distances imply equality in \eqref{eq:abellimit317} at the prescribed places.

Conversely, equality in \eqref{eq:abellimit317} on the diagonal forces $a_i=d_{0i}$, and off it gives $d_{ij}=a_i+a_j-2b_{ij}$. Substitution in the triangle inequalities and \eqref{eq:limits317} gives \eqref{eq:triangle315}. This proves necessity at the bound. On the single marked component exclude the union of the countably many exceptional sets over the finite list of choices. A remaining smooth point gives one source $J$ for the entire list. For all nonnegative multiplicities with nonempty product, Lemma~\ref{mix} gives
\[
 \D\left(\prod_{i=1}^lY_i^{k_i}\right)
 \simeq\bigoplus_i M_{ii}^{\oplus\binom{k_i+1}{2}}
 \oplus\bigoplus_{i<j} M_{ij}^{\oplus k_i k_j}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]

Take $l=1$ and let $S$ consist of $2$ and the primes dividing $|M|$. For each $p\in S$ write
\[
 M_p\simeq\bigoplus_{j=1}^r\ZZ/p^{a_{p,j}}\ZZ .
\]
The generator bound allows us to pad this list with zeros. Assign its entries to the $r$ places above $p$. For example, for $\ZZ/4\oplus\ZZ/12$ and $r=2$, use $(2,2)$ above two and $(1,0)$ above three.

Theorem~\ref{array} gives a quotient $Y$ of the simple Jacobian $J$ with $\D(Y)\simeq\mathcal B_{YY}\simeq M$. It is simple by isogeny. Its endomorphism ring and the assertion on rational Hodge classes follow from the same theorem. By Lemma~\ref{mix},
\[
 \D(Y^k)\simeq\D(Y)^{\oplus k}\oplus\mathcal B_{YY}^{\oplus\binom{k}{2}}
 \simeq M^{\oplus\binom{k+1}{2}}.
\]
Finally $s_Y=\exp\mathcal B_{YY}=\exp M$ and $s_Y\mid d_Y\mid\exp\D(Y)$, giving both equalities. The zero group corresponds to taking every entry zero.
\end{proof}

The dimension in Theorem~\ref{main} depends on the choices in both the hyperelliptic degeneration and the covering construction. It would be interesting to determine the least possible dimension for fixed $M$ and $r$.

\clearpage
\appendix
\section{Connected monodromy in cellular coordinates}
\label{matrixproof}
We give a second proof of the group calculation in Lemma~\ref{mon}. It uses the same algebraic family, the action of the periods and the upper bound given by the polarization. It does not use the relative chain computation, the spanning operator $T$, or the lifted-strip argument. We use a cellular form of the parabolic cohomology method of Dettweiler and Wewers \cite{DW}. We include the integral basis algorithm and the braid convention.

\paragraph{Cell matrices and an integral basis.}
Use left permutation matrices $g_i$ on $E=\ZZ^{\FF_c}$, $g\delta_j=\delta_{g(j)}$. For the right sheet action of $(v,d)$ in Section~4 the matrix label is $g(j)=vj-d$: the lifted edge ends at $g^{-1}(j)=(j+d)/v$. The change $(v,d)\mapsto(v,-d)$ is conjugation by $a$, so it preserves products and kernel words. Choose meridians with product one. The tuple is
\[
           g_1,\ldots,g_k,\ \underbrace{a,\ldots,a}_{s=2h+1},
 \qquad g_1\cdots g_k=a,\qquad a(j)=-j .
\]
The exterior permutations generate $G$, since their product supplies the omitted branch. Put $b=k+s$. Here $g_{k+1}=\cdots=g_b=a$. A column $z=(z_i)\in E^b$ represents a cohomology class precisely when
\begin{equation}\label{cell}
 \sum_{i=1}^b g_1\cdots g_{i-1}z_i=0,\qquad
 \sum_{j\in D}z_i(j)=0\quad(D\text{ a cycle of }g_i),
 \qquad z\sim z+((1-g_i)v)_i .
\end{equation}
Indeed cut the punctured sphere along a bouquet of based meridians. Its lifted edges are indexed by $(i,j)$, going from $j$ to $g_i^{-1}j$ in this convention. The first rows are the lifted outer faces. Each cycle of $g_i$ gives one cap with the opposite boundary orientation. This construction includes the unramified letters. The edge coboundaries, up to sign, give the last relation. Equivalently a word satisfies $z(xy)=z(x)+g_x z(y)$ and the sum along a filled meridian cycle vanishes. In particular $z_i\in(1-g_i)E$ integrally by successive differences on each cycle.

Let $F$ be the face matrix in \eqref{cell} with negative cap rows, and $D$ the stacked $1-g_i$ with the last column deleted. Choose a primal spanning tree $T_0$, then a dual spanning tree $T_1$ on the remaining edges. For definiteness scan in meridian order and then increasing letter order, retaining each edge joining distinct components. The latter graph is connected since a cut of dual vertices would give a nonempty boundary cycle supported on a primal tree. Denote the remaining edges by $R_0$, delete the last row of $F$ to get $F'$ and write $P_A$ for restriction to edges $A$. Define
\[
 B_{T_0}=0,\quad B_{R_0}=I,\quad
 B_{T_1}=-(F'_{:,T_1})^{-1}F'_{:,R_0},\qquad
 Q=P_{R_0}-D_{R_0}D_{T_0}^{-1}P_{T_0}.
\]
Both inverses are reduced tree incidence inverses and have integer entries. Subtracting the unique coboundary that clears $T_0$ proves $BQz\sim z$ on $\ker F$. We also have $FB=0$, $QD=0$ and $QB=I$. Thus the columns of $B$ are a basis of $H^1$ and the rows of $Q$ are actual cycles giving the dual integral basis of $H_1$ (the evaluation pairing is perfect).

\paragraph{Braid matrices.}
Pair a permutation and a column as $(g,z)$ with multiplication
$(g,z)(h,w)=(gh,z+gw)$. A positive crossing sends $(X,Y)$ to $(XYX^{-1},X)$. Its linear matrix on the two columns is
\[
       \begin{pmatrix}1-ghg^{-1}&g\\1&0\end{pmatrix}.
\]
This follows by evaluating the two new meridians, the first going along the old first meridian, around the second, and back. Update the permutations at each crossing. For a returning word with accumulated matrix $A$, the matrix on cohomology is $M=QAB$ and the dual homology transport preserving the evaluation pairing is $M^{-t}$. If $M$ is viewed instead as literal pullback by a given endpoint diffeomorphism, the pushforward by that same diffeomorphism is $M^t$. This reverses the loop convention and leaves the generated group unchanged. A full twist on a consecutive interval conjugates each entry by its product. If the product permutation is one and the product column is $u$, the twist adds $(1-g_i)u$ at each position of the interval. The product column stays fixed. Consequently its logarithm is $M-I$ and the square of that logarithm is zero. Conjugate such twists by arbitrary braid paths, always using the permutation tuple at the far end to check the product condition. The resulting loops preserve the marked tuple. A further finite marking allows a positive power, which only rescales the logarithm in characteristic zero.

For an explicit inverse check, the move on a pair $(U,V)$ in the semidirect product is undone by $(V,V^{-1}UV)$. Both sides of the three-strand braid relation send $(X,Y,Z)$ to
\[
  (XYZY^{-1}X^{-1},XYX^{-1},X).
\]
The total product is unchanged, the local conjugacy conditions are carried along, and simultaneous conjugation by $(1,v)$ adds the indicated coboundaries. Thus the formula acts on the capped complex in degree-one cohomology even along paths with different endpoint tuples.

\paragraph{Tail and central coordinates.}
Work now over $\QQ$. Write $y_1,\ldots,y_s$ for the tail columns, all in $W^-=(1-a)E_\QQ$. Put $\Delta_j=y_j-y_{j+1}$. The common kernel $U'$ of the differences is the central cohomology: its common tail value is the value on the product of the odd number of meridians. A coboundary kills this common value. For $1\le j<s$ write $b_j(w)$ for the column having $w$ at tail positions $j,j+1$ and zero elsewhere. These give a direct complement $L'$ of $U'$. Indeed
\[
        \Delta_i b_j=(\delta_{i,j+1}-\delta_{i,j-1})I
\]
has determinant one as a block chain of even length. The pair logarithms are $2b_j\Delta_j$. They are infinitesimally symplectic with images spanning $L'$ and common kernel $U'$, so the splitting is orthogonal. On $L'$ these matrices give the diagonal $\mathfrak{sp}_{2h}$ by bracketing consecutive squares in the chain. In particular the invariant alternating form there is the chain form tensored with a nondegenerate symmetric form on the multiplicity space, by irreducibility of the standard symplectic representation. The periods act on the columns by the sums of translations: the correspondence on a generic fiber is the sum over the $G_0$-orbit of the displacement, and commutes with the permutation action. Thus the embedding spaces on $W^-$ are the same Fourier orbit spaces as before.

\paragraph{Transport using exterior suffixes.}
Denote the first tail pair by $Y$ and a nonempty exterior suffix by $X$, also using these symbols for their products in the semidirect group. Cross the two blocks positively twice, using parallel strands within each. The entries of $Y$ are conjugated by $X$ and those of $X$ by $XYX^{-1}$. This follows by iterating the crossing formula, first moving $Y$ to the left and then back. The permutation of $Y$ is always one. Its column $u=\Delta_1$ is carried to $g_X u$ and exterior permutations are unchanged. If $u=0$ the whole exterior tuple of columns stays fixed. The same rules with inverse transport hold for inverse block moves. Products of suffix words and their inverses give every exterior word, since a meridian is a suffix times the inverse of the next suffix. We write $P_w$ for a sequence chosen so the successive left conjugations multiply to the word $w$ when $u=0$. In general the transported pair product still has column $g_w u$.

At the transported tuple twist together the first four tail entries and subtract the logarithms of the separate first and second pairs. The resulting map has equal outputs in each pair and no others. Pull back by $P_w^{-1}$. The first pair output has zero product column, so this inverse transports it without changing exterior columns. The resulting matrix on the original tuple is
\begin{equation}\label{crosspair}
 b_1(1-a)g_w^{-1}\Delta_3+b_3(1-a)g_w\Delta_1 .
\end{equation}
Indeed the first transported reflection is $g_wag_w^{-1}$ and the two product columns are $g_w\Delta_1,\Delta_3$. This explains why these paths do not need to stabilize the tuple before the intermediate twist.

Over $\CC$, translations give Fourier projectors and the multiplicative subgroup connects every pair of characters in each orbit. Thus the second block in \eqref{crosspair} spans all matrices separately on each compressed orbit of dimension $m/2$, because $(1-a)/2$ is the projection onto $W^-$. The first block is its required symplectic partner, by infinitesimal symplecticity. The first and third chain vectors are independent and orthogonal, including for $h=2$. Conjugation by the diagonal symplectic group takes them to any such ordered pair by extending to symplectic bases. Taking one vector in each of two complementary nonzero symplectic summands of the chain space therefore gives every mixed tensor between these summands with arbitrary multiplicity indices on a single embedding. Bracketing two such tensors with one vector fixed and the other two pairing to one gives the square of that fixed vector. Polarization gives the entire tail symplectic algebra separately at every embedding.

\paragraph{Detecting the center without a relative path.}
Take any $z\in U'$ and normalize all tail entries to zero. For an exterior word $w$ with $g_w=1$, the move $P_w$ returns the permutation tuple. Its first two tail columns now both equal $(1-a)z(w)$, and the others vanish. Conjugate the logarithm for positions $2,3$ by this path. Its first difference is
\begin{equation}\label{detection}
  \Delta_1 P_w^{-1}(2b_2\Delta_2)P_w z=-2(1-a)z(w).
\end{equation}
The inverse preserves the first difference since $g_w=1$. Here the kernel is taken in the free group on the exterior meridians, before imposing any relation on them. No claim that the lifts of its generators are trivial is used. Suppose every such tail output vanishes. For any exterior word $x$, the conjugate $xwx^{-1}$ is another kernel word, with column $g_x z(w)$. Hence $z(w)$ is fixed by all conjugates of $a$. These include all affine reflections, whose pairwise products contain every translation. The only invariant columns are constant and each $z(w)$ has coordinate sum zero. Thus $z$ vanishes on the kernel of the exterior permutation representation. It factors through a cocycle on the finite group $G$. With $v=|G|^{-1}\sum_{g\in G}z(g)$ the cocycle identity gives $z(g)=(1-g)v$. The exterior product has permutation $a$ and zero column by the sphere relation, so $(1-a)v=0$ as well. This same coboundary kills every tail entry. This proves joint injectivity on $U'$.

For each embedding the central-to-tail blocks just obtained have zero common kernel there. Isolate the mixed blocks by subtracting their conjugates under minus the identity on that tail factor and dividing by two. Their rows span the central dual. The associative span of the tail symplectic group is its full matrix algebra, so the mixed tensors span the entire mixed space under conjugation. For a central vector $u$ and tail vectors $v,w$ with $\langle v,w\rangle=1$, the bracket of $u\odot v$ and $u\odot w$ is a nonzero multiple of $u^2$. The Zariski closure contains the one-parameter groups of these square-zero logarithms because it contains their integral powers. The Lie algebra thus contains the product of the full symplectic algebras. Since it centralizes $H$ and preserves the pairing, this is equality. Connectedness of each complex symplectic factor gives the claimed identity component. The argument uses the rational Lie algebra only. It does not assert equality of integral monodromy groups.

\paragraph{A small matrix.}
Take $c=5,r=1,h=2$ with exterior maps $2x,(x+1)/2,-x-1$ and five copies of $-x$ modulo five. Number the edges from zero. The free indices are $18,19,23,24,28,29,33,34,38,39$. On these coordinates the first pair acts on cohomology by
\[
 I_{10}+\begin{pmatrix}
 2I_2&-2I_2&0\\2I_2&-2I_2&0\\0&0&0_{6}
 \end{pmatrix}.
\]
This example tests the representation, independently of the large genus requirement in Theorem~\ref{thm:hyp317}.

\medskip
\noindent{\large\bfseries Acknowledgements}\par
\small\noindent\textbf{Funding.}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\smallskip\noindent\textbf{AI Declaration.}
The author used OpenAI's ChatGPT to search and compare the literature, develop and check proof strategies and arguments, construct examples, and draft and revise the text. The precise model versions used in earlier sessions could not be confirmed. The author takes responsibility for the statements, proofs, references and exposition.

\smallskip\noindent\textbf{Computational checks.}
Python and NumPy were used to check sample integral bases, braid matrices, Lie ranks modulo 1009, dyadic projectors, lattice inequalities, finite coefficient Ext complexes, polynomial denominators, signed cap identities, assignment fibers, compositions of graph contractions and integral transfers from regular covers. The proofs do not rely on these computations.

\end{document}